\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  % disable illegal ligatures
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={Closed three-manifolds as hypersurfaces of Euclidean four-space: compactness, the homogeneous geometries, and total absolute curvature},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Closed three-manifolds as hypersurfaces of Euclidean four-space:
compactness, the homogeneous geometries, and total absolute curvature}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{October 2026; revised December 2026}

\begin{document}
\maketitle
\begin{abstract}
Let \((\Sigma, g)\) be a closed Riemannian three-manifold, and let
\(\mathbb M = -G\) be its negative Einstein endomorphism. Where
\(\det\mathbb M > 0\), the companion paper {[}MA{]} reduces
realizability as a hypersurface of \(E^4\) to one equation,
\(F(g) = 0\), and studies it locally. Here we treat the global
questions.

\begin{itemize}
\tightlist
\item
  \textbf{Compactness.} A closed realization has
  \(\det\mathbb M \geq R^{-6}\) at a point farthest from any centre,
  where \(R\) is that distance, and so
  \(\max\det\mathbb M \geq 125/(8\,\mathrm{diam}^6)\) by Jung's theorem.
  If \(\det\mathbb M > 0\) everywhere, the realization is a strictly
  convex embedded sphere, unique up to rigid motion. So a closed
  connected metric with \(\det\mathbb M > 0\) is realizable iff
  \(\Sigma\) is simply connected and \(F(g) = 0\). No closed
  three-manifold other than \(S^3\) carries such a realizable metric.
\item
  \textbf{The homogeneous geometries.} A realizable closed metric with
  \(\det\mathbb M > 0\) and constant scalar curvature is round, and so
  is every compact locally homogeneous realization. Locally, constant
  \(\mathbb M\)-eigenvalues with \(\det\mathbb M > 0\) force constant
  curvature, a case of Tsukada's classification. This recovers Agaoka
  and Hashinaga's list of the left-invariant metrics that embed locally.
  The eight Thurston geometries are worked as checks.
\item
  \textbf{Total absolute curvature.}
  \(J(g) = \int\sqrt{\det\mathbb M}\,dV\) equals \(2\pi^2\) on every
  closed realizable metric with \(\det\mathbb M > 0\), so any other
  value excludes realizability. At the round sphere \(J\) is stationary.
  Its second variation on transverse-traceless tensors of level \(n\) is
  \(-(\mu_n + 2)(\mu_n + 3)/16\) times the squared norm,
  \(\mu_n = n^2 - 3\), and its radical is exactly the conformal and Lie
  directions. \(J\) is stationary at every realizable metric in
  \(\mathcal U\). On conformal rays \(J\) is flat to third order, and
  its quartic coefficient is never positive. Along the conformal path of
  {[}MA{]}, \(J = 2\pi^2 - \pi^2t^4/12 + O(t^6)\). On every closed
  orientable three-manifold \(J\) is stationary at every metric in
  \(\mathcal U\) with \(F(g) = 0\). On the left-invariant metrics of
  \(S^3\), \(J \le 2\pi^2\) with equality only at the round metric, its
  only critical point there, and a non-round one is not even conformally
  immersible in \(E^4\). Whether a conformal factor \(f\) leaves \(J\)
  flat to fourth order is a Codazzi condition on a tensor built from
  \(\nabla^2f + f\gamma\); locally it has solutions beyond the known
  families, depending on six functions of one variable.
\item
  \textbf{Non-convex realizations.} Embedded hypersurfaces of revolution
  are non-convex exactly around their necks. For the radial graphs
  \(r = 1 + \varepsilon\cos2\chi\), convexity is lost at
  \(\varepsilon = 1/5\) in a Whitney cusp of the Gauss map. With
  \(\delta = \varepsilon - 1/5\), the relative excess \(J/2\pi^2 - 1\)
  then grows as \(500\,\delta^{3/2}/(9\sqrt2\,\pi)\).
\item
  \textbf{Connectivity, and the round sphere.} Modulo isometry, the
  closed realizable metrics with \(\det\mathbb M > 0\) form a
  contractible family, contracted by an explicit equivariant path. The
  embedded hypersurfaces of revolution join the round sphere through the
  degenerate locus. We collect the characterisations of the round
  sphere, with their hypotheses.
\end{itemize}

Every displayed result is reproduced by a script; Appendix V indexes
them.
\end{abstract}

\emph{This is the companion of {[}MA{]}, which studies the realizability
operator locally. It treats the global questions, and supersedes the
author's earlier mathematics papers 2, 3 and 5 (Thrussell 2026b, c, e)
and the global part of paper 4 (Thrussell 2026d). Appendix C lists every
statement that changes.}

\emph{The verification scripts for this paper (tests 345--353, 355, 624,
628, 639, 666, 3001, 3003--3008, 3019, 3020 and 3025), with their run
log, are deposited with it at Zenodo, DOI
\href{https://doi.org/10.5281/zenodo.23805266}{10.5281/zenodo.23805266}.
The author's earlier work is archived under concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
Appendix V indexes every displayed result against the script that
reproduces it, and discloses the use of large-language-model systems.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{The question.} Which closed Riemannian three-manifolds are
hypersurfaces of Euclidean four-space, and how do the realizable metrics
sit among all metrics? In the \(C^1\) category the answer is ``all of
them, whenever there is a short immersion'' (Nash 1954; Kuiper 1955). In
the \(C^2\) category the second fundamental form exists, and the Gauss
and Codazzi equations constrain it. This paper works in that category
and above, on closed manifolds; §2.1 says which statements need three
derivatives.

\textbf{What {[}MA{]} supplies.} In dimension three the Gauss equation
is \(\mathbb M = \mathrm{adj}\,K\), with \(\mathbb M = -G\) the negative
Einstein endomorphism. On \(\{\det\mathbb M > 0\}\) it is solved by
\(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\) for every metric,
and the second fundamental form of any realization there is
\(\pm\tilde K\). Realizability is therefore governed by the
realizability operator \(F(g) = \mathrm{Cod}(\tilde K(g))\). {[}MA{]}
studies \(F\) locally:

\begin{itemize}
\tightlist
\item
  the reduction, with the gate \(\det\mathbb M \geq 0\) and global
  sufficiency on simply connected domains;
\item
  the principal symbol, involutivity and meagreness;
\item
  the linearisation at the round sphere;
\item
  a non-round family solved completely;
\item
  the degenerate locus;
\item
  a chiral form.
\end{itemize}

This paper uses those results and does not repeat them. The reduction
itself is classical (Beez 1876; Killing 1885; Thomas 1936), and the
local zero set of \(F\) has been characterized intrinsically (Rivertz
1999; Agaoka and Hashinaga 2022).

\textbf{What compactness adds.} Four things.

\begin{itemize}
\tightlist
\item
  A closed hypersurface has a point where its second fundamental form is
  definite. That one point, together with the reduction, decides a great
  deal intrinsically (§3).
\item
  On a homogeneous metric the realizability question becomes algebraic,
  and on a compact one it has a single answer (§4).
\item
  The degree of the Gauss map makes total absolute curvature a global
  invariant. Its intrinsic form
  \(J(g) = \int\sqrt{\det\mathbb M}\,dV_g\) can be computed for any
  metric (§5).
\item
  The realizable metrics on the convex branch form a connected family
  that flows to the round sphere, while the non-convex ones are reached
  only through the degenerate locus (§§6--7).
\end{itemize}

\textbf{What is classical.} Much of what we use is old, and is cited
where it is used:

\begin{itemize}
\tightlist
\item
  the convexity and embedding theorems for compact hypersurfaces with
  definite second fundamental form (Hadamard 1897; van Heijenoort 1952;
  Chern and Lashof 1957, 1958; Sacksteder 1960; do Carmo and Lima 1969);
\item
  the integral formulas of Minkowski and Hsiung (Hsiung 1954), and the
  classification of isoparametric hypersurfaces of Euclidean space
  (Segre 1938; Cartan 1938);
\item
  Hilbert's theorem on complete surfaces of constant negative curvature
  (Hilbert 1901; Efimov 1964);
\item
  the Alexandrov--Fenchel inequalities (Schneider 2014);
\item
  the volume-preserving mean curvature flow (Huisken 1987);
\item
  the left-invariant metrics on three-dimensional Lie groups (Milnor
  1976) and the eight geometries (Thurston 1997);
\item
  the classification of curvature-homogeneous hypersurfaces of Euclidean
  space (Tsukada 1988), and of the left-invariant metrics on
  three-dimensional Lie groups that embed locally in \(E^4\) (Agaoka and
  Hashinaga 2017).
\end{itemize}

In Lorentzian signature the corresponding functional, the Einstein
volume, is non-decreasing along the cross-curvature flow and stationary
exactly at the metrics that embed in Minkowski space (Bryan, Ivaki and
Scheuer 2019). What is offered here is the intrinsic form of the
Euclidean statements, made possible by the reduction of {[}MA{]}, and
the computations that follow from it.

\textbf{Main results.} \(\mathcal U\) denotes the metrics with
\(\det\mathbb M > 0\) everywhere.

\begin{itemize}
\tightlist
\item
  \textbf{§3, compact realizations.}

  \begin{itemize}
  \tightlist
  \item
    A realizable closed metric has \(\det\mathbb M \geq R^{-6} > 0\) at
    a point farthest from any chosen centre, where \(R\) is that
    distance. So no closed metric with \(\det\mathbb M \leq 0\)
    everywhere is realizable. By Jung's theorem,
    \(\max\det\mathbb M \geq 125/(8\,\mathrm{diam}(g)^6)\).
  \item
    A realizable closed metric in \(\mathcal U\) has \(\mathbb M > 0\).
    Its realization is the boundary of a strictly convex body, unique up
    to rigid motion, and a radial graph over the unit sphere. The
    manifold is \(S^3\).
  \item
    So a closed connected metric in \(\mathcal U\) is realizable iff
    \(\pi_1(\Sigma) = 1\) and \(F(g) = 0\), and no closed three-manifold
    other than \(S^3\) carries a realizable metric in \(\mathcal U\).
  \end{itemize}
\item
  \textbf{§4, the homogeneous geometries.}

  \begin{itemize}
  \tightlist
  \item
    On a closed manifold, a realizable metric in \(\mathcal U\) with
    constant scalar curvature, or with constant
    \(\mathrm{tr}\,\tilde K\), is round. So a compact locally
    homogeneous metric is realizable only if it is a round \(S^3\). No
    list of geometries and no simple-connectivity hypothesis is needed.
  \item
    Locally, a metric with constant \(\mathbb M\)-eigenvalues and
    \(\det\mathbb M > 0\) is realizable on no open set unless it has
    constant curvature (contained in Tsukada 1988). So a left-invariant
    metric on a three-dimensional Lie group is realizable on some open
    set iff it is flat, of constant positive curvature, or locally
    \(H^2\times\mathbb R\) (Agaoka and Hashinaga 2017; a short proof
    here).
  \item
    The eight Thurston geometries become worked checks. \(\mathrm{Sol}\)
    fails Codazzi with an invariant residual norm of 16, and the
    complete \(H^2\times\mathbb R\) is not realizable (Hilbert).
  \end{itemize}
\item
  \textbf{§5, total absolute curvature.}

  \begin{itemize}
  \tightlist
  \item
    On a closed manifold, \(J(g) = \int\sqrt{\det\mathbb M}\,dV\) is at
    least \(2\pi^2\) on every realizable metric, and exactly \(2\pi^2\)
    on every realizable metric in \(\mathcal U\). So \(J \neq 2\pi^2\)
    certifies non-realizability in \(\mathcal U\).
  \item
    At the round sphere \(J\) is stationary. Its second variation on TT
    level \(n\) is \(-(\mu_n + 2)(\mu_n + 3)/16\) times the squared
    norm, and its radical is exactly the conformal and Lie directions.
  \item
    On conformal rays \(J\) is flat to third order for every conformal
    factor. Along the conformal path of {[}MA{]},
    \(J = 2\pi^2 - \pi^2t^4/12 + O(t^6)\), so that path is not
    realizable.
  \item
    Every realizable metric in \(\mathcal U\) is a critical point of
    \(J\). So on every conformal ray the quartic coefficient is
    \(Q(df\otimes df) \leq 0\), and it vanishes exactly when
    \(df\otimes df\) has no transverse-traceless part.
  \item
    That happens beyond the zonal factors: for every restriction of a
    function whose Hessian has rank at most one near \(S^3\), which
    includes non-zonal polynomials, cones and tangent developables.
    Among factors invariant under the rotations of a 2-plane it happens
    exactly for the developable graphs. In general it happens exactly
    when \(-\mathrm{adj}\,L_f + \tfrac12\sigma_2(L_f)\gamma\), with
    \(L_f = \nabla^2f + f\gamma\), is a Codazzi tensor: a local equation
    of third order. Where \(L_f\) has a double eigenvalue its solutions
    are the known ones. Where its eigenvalues are distinct the system is
    involutive, with local solutions depending on six functions of one
    variable, so locally the known families are not all.
  \item
    \(J\)'s integrand is \(\sqrt{\det(-G_{ab})}\,d^3x\), and
    stationarity holds on every closed orientable three-manifold, at
    every metric in \(\mathcal U\) with \(F(g) = 0\), by an exterior
    identity for the shape 1-forms.
  \item
    On the left-invariant metrics of \(S^3\) none is on the indefinite
    branch, \(J \le 2\pi^2\) on \(\mathcal U\) with equality and
    criticality only at the round metric, and a non-round one has
    Chern--Simons invariant strictly between two integers, so it is not
    even conformally immersible in \(E^4\).
  \end{itemize}
\item
  \textbf{§6, embedded non-convex realizations.}

  \begin{itemize}
  \tightlist
  \item
    An embedded hypersurface of revolution is non-convex exactly around
    its necks. So realizable non-convex metrics are plentiful, and on a
    closed one the non-convex region always sits behind a degenerate
    locus.
  \item
    For the radial graphs \(r = 1 + \varepsilon\cos2\chi\), convexity is
    lost at \(\varepsilon = 1/5\), where the Gauss map acquires a pair
    of folds in a Whitney cusp. With \(\delta = \varepsilon - 1/5\), the
    relative excess \(J/2\pi^2 - 1\) then grows as
    \(500\,\delta^{3/2}/(9\sqrt2\,\pi)\).
  \end{itemize}
\item
  \textbf{§7, connectivity.}

  \begin{itemize}
  \tightlist
  \item
    Modulo isometry, the smooth closed realizable metrics in
    \(\mathcal U\) are the centred support functions modulo \(O(4)\).
    That is a convex cone divided by a linear action fixing the round
    sphere, so it is contractible by an explicit equivariant straight
    line, through realizable metrics.
  \item
    Huisken's flow is a second contraction, with mode rates
    \(-[\ell(\ell + 2) - 3]/R^2\).
  \item
    The embedded hypersurfaces of revolution, convex or not, also form a
    convex family, so the non-convex ones join the round sphere through
    the degenerate locus.
  \end{itemize}
\item
  \textbf{§8, characterisations of the round sphere}, each with its
  hypotheses: constant curvature invariants; constant mean curvature
  (Alexandrov), and the local isoparametric version; equality in
  Alexandrov--Fenchel, in Schneider's normalisation; Minkowski's
  inequality; the bound
  \(\int\lvert K\rvert^3\,dV \geq 6\sqrt3\,\pi^2\), a one-line
  consequence of Chern and Lashof; and Steiner's chain, under which
  \(\int R\,dV\) is exactly invariant under corrugation.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{preliminaries}{%
\subsection{2. Preliminaries}\label{preliminaries}}

\hypertarget{from-ma}{%
\subsubsection{2.1 From {[}MA{]}}\label{from-ma}}

Conventions are those of {[}MA, §2{]}:

\begin{itemize}
\tightlist
\item
  \(x : \Sigma \to E^4\) is an immersion with unit normal \(N\), and
  \(K_{ab} = -N\cdot\partial_a\partial_bx\), so the unit sphere with
  outward normal has \(K = g\);
\item
  a metric of class \(C^k\), \(k \geq 3\), is \textbf{realizable} if it
  admits an isometric immersion of class \(C^3\);
\item
  \(\mathbb M = -G\) as an endomorphism, where
  \(G = \mathrm{Ric} - \tfrac12R\,g\) is the Einstein tensor, so
  \(\mathrm{tr}\,\mathbb M = R/2\); \(\mathcal U\) is the open set of
  metrics with \(\det\mathbb M > 0\) everywhere;
\item
  \(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\) on \(\mathcal U\),
  and \(F(g) = \mathrm{Cod}(\tilde K(g))\).
\end{itemize}

\emph{Regularity.} Lemma 3.1, Theorem 3.2, Corollary 3.3 and Theorem
3.5(1), (2) and (4) use only the Gauss equation and second derivatives
of \(x\). They hold for \(C^2\) isometric immersions of \(C^2\) metrics,
and there ``realizable'' may be read at that regularity. Whatever uses
the Codazzi equation, \(F\) or the fundamental theorem of hypersurfaces
needs the definition above. A smooth realizable metric in \(\mathcal U\)
has smooth realizations: \(K = \pm\tilde K\) is smooth (fact 2 below),
and so is every solution of the Gauss--Weingarten system with smooth
coefficients.

We use five facts.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Gauss.} For a hypersurface, \(\mathbb M = \mathrm{adj}\,K\),
  so \(\det\mathbb M = (\det K)^2\) {[}MA, (2.2)--(2.3){]}. In an
  eigenframe \(K = \mathrm{diag}(k_1, k_2, k_3)\),
  \(\mathbb M = \mathrm{diag}(k_2k_3, k_1k_3, k_1k_2)\): the eigenvalues
  of \(\mathbb M\) are the sectional curvatures of the principal planes.
\item
  \textbf{Branch} {[}MA, Theorem A(3){]}. Where \(\det K \neq 0\),
  \(K = \mathrm{sign}(\det K)\,\tilde K\).
\item
  \textbf{Global sufficiency} {[}MA, Theorem A(4){]}. If \(\Sigma\) is
  connected and simply connected and \(g \in \mathcal U\), then \(g\) is
  realizable iff \(F(g) = 0\), uniquely up to a rigid motion. For
  general connected \(\Sigma\), \(g\) is realizable iff \(F(g) = 0\) and
  the monodromy of the developing immersion is trivial.
\item
  \textbf{Convexity} {[}MA, Theorem A(5){]}. \(\mathbb M > 0\) iff
  \(\tilde K\) is definite iff a realization is locally strictly convex.
\item
  \textbf{Meagreness} {[}MA, Theorem D{]}. On a closed \(\Sigma\) the
  zero set of \(F\) is nowhere dense in \(\mathcal U^{k,\alpha}\) and in
  the space of all \(C^{k,\alpha}\) metrics.
\item
  \textbf{TT-admissibility from \(R \ge 0\)} {[}MA, Corollary 4.2a{]}.
  On \(\mathcal U\), nonnegative scalar curvature
  \(R = 2\sigma_2(\tilde K) \ge 0\) forces the first Newton tensor
  \(T_1 = \sigma_1g - \tilde K\) to be definite on both branches
  (\(c \le ab/(a + b) < \min(a, b)\) on the indefinite branch), so the
  realizability symbol is TT-injective everywhere on \(\mathcal U\)
  whenever \(R \ge 0\) (\texttt{test\_666} P1--P4).
\end{enumerate}

\hypertarget{the-gauss-map-and-its-degree}{%
\subsubsection{2.2 The Gauss map and its
degree}\label{the-gauss-map-and-its-degree}}

For an immersion of a closed oriented three-manifold with unit normal
\(N\), the Gauss map \(\nu = N : \Sigma \to S^3\) has Jacobian
\(\det K\). So
\[\int_\Sigma \det K\,dV = \deg(\nu)\,\lvert S^3\rvert = 2\pi^2\deg(\nu). \tag{2.1}\]
For an embedding onto the boundary of a compact region
\(\Omega \subset E^4\), with outward normal, \(\deg\nu = \chi(\Omega)\)
(Hopf). It is not \(\chi(\Sigma)\), which is zero for every closed
three-manifold. The \textbf{total absolute curvature} of the immersion
is \(\int\lvert\det K\rvert\,dV\). Its intrinsic counterpart, defined
for every metric with \(\det\mathbb M \geq 0\), is
\[J(g) = \int_\Sigma\sqrt{\det\mathbb M}\;dV_g. \tag{2.2}\] By fact 1,
\(J(g) = \int\lvert\det K\rvert\,dV\) for every realization of \(g\).
Chern and Lashof (1957) bound the total absolute curvature below by the
sum of the Betti numbers. They integrate over the unit normal bundle,
which double-covers a two-sided hypersurface, so their bound for \(S^3\)
reads \(2\). In the one-sided normalisation used here it reads
\(\int\lvert\det K\rvert\,dV \geq \lvert S^3\rvert = 2\pi^2\), with
equality iff the immersion is a convex embedding. Neither
\(\lvert\det K\rvert\,dV\) nor \(J\) needs a global normal:
\(\lvert\det K\rvert\) does not depend on the sign of \(N\), and the
unit normal bundle double-covers \(\Sigma\) whether or not \(\Sigma\) is
orientable. So the bound holds for every closed immersed hypersurface,
orientable or not. Only (2.1) needs an orientation.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{compact-realizations}{%
\subsection{3. Compact realizations}\label{compact-realizations}}

\hypertarget{the-farthest-point}{%
\subsubsection{3.1 The farthest point}\label{the-farthest-point}}

\textbf{Lemma 3.1.} \emph{Let \(x : \Sigma \to E^4\) be a \(C^2\)
immersion of a closed three-manifold, \(o \in E^4\) a point, and
\(p \in \Sigma\) a point where \(\lvert x - o\rvert\) is maximal, with
value \(R > 0\). Let \(N(p) = (x(p) - o)/R\). Then \(N(p)\) is normal to
\(\Sigma\) at \(p\), and with respect to it}
\[K_p \;\geq\; \frac1R\,g_p\] \emph{as quadratic forms. Every principal
curvature at \(p\) is at least \(1/R\), and \(\det K(p) \geq R^{-3}\).}

\emph{Proof.} Put \(f = \tfrac12\lvert x - o\rvert^2\). At the maximum,
\(df = (x - o)\cdot dx = 0\), so \(x(p) - o\) is normal, and the Hessian
is nonpositive. In coordinates,
\(\partial_a\partial_bf = \partial_ax\cdot\partial_bx + (x - o)\cdot\partial_a\partial_bx = g_{ab} - RK_{ab}\)
at \(p\), with \(K\) taken with respect to \(N(p)\). So
\(g - RK \leq 0\). \(\square\)

\textbf{Theorem 3.2 (the farthest-point bound).} \emph{Let
\((\Sigma, g)\) be a closed Riemannian three-manifold that is
realizable. Then \(\det\mathbb M \geq 0\) everywhere, and for every
\(o \in E^4\),} \[\det\mathbb M(p) \;\geq\; R^{-6} \;>\; 0\] \emph{at
any point \(p\) farthest from \(o\), with \(R = \lvert x(p) - o\rvert\).
The round sphere of radius \(R\) attains equality at every point.}

\emph{Proof.} \(\det\mathbb M = (\det K)^2\) (fact 1) and Lemma 3.1. On
the sphere of radius \(R\) about \(o\), \(K = g/R\). \(\square\)

\textbf{Corollary 3.3.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{No closed Riemannian three-manifold with
  \(\det\mathbb M \leq 0\) everywhere is realizable. This excludes:}

  \begin{itemize}
  \tightlist
  \item
    \emph{every flat three-manifold;}
  \item
    \emph{\(S^2\times S^1\) with a product metric;}
  \item
    \emph{the compact quotients of \(H^2\times\mathbb R\) with a product
    metric;}
  \item
    \emph{every closed metric with \(\det\mathbb M < 0\) somewhere and
    \(\leq 0\) elsewhere.}
  \end{itemize}

  \emph{Each of the three named geometries has
  \(\det\mathbb M \equiv 0\).}
\item
  \emph{(An intrinsic bound.) If \((\Sigma, g)\) is closed and
  realizable, then}
  \[\max_\Sigma\det\mathbb M \;\geq\; \frac{125}{8\,\mathrm{diam}(g)^6}.\]
\end{enumerate}

\emph{Proof.} (1) For \(S^2(r)\times S^1\),
\(\mathbb M = \mathrm{diag}(0, 0, r^{-2})\), with the nonzero entry on
the circle factor. For \(H^2(-r^{-2})\times S^1\) the same holds with
\(-r^{-2}\). Flat metrics have \(\mathbb M = 0\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  The image \(x(\Sigma)\) has Euclidean diameter at most the intrinsic
  diameter \(d = \mathrm{diam}(g)\), since \(x\) does not increase
  lengths of curves. By Jung's theorem (Jung 1901) it lies in a closed
  ball of radius \(d\sqrt{2/5}\), the circumradius of a regular simplex
  of edge \(d\) in \(\mathbb R^4\). Take \(o\) the centre of the
  smallest such ball. A farthest point is at distance
  \(R \leq d\sqrt{2/5}\), and Theorem 3.2 gives
  \(\det\mathbb M \geq R^{-6} \geq (5/2)^3d^{-6}\). \(\square\)
\end{enumerate}

\emph{Checks.} Theorem 3.2 is checked in exact arithmetic at the vertex
of a general ellipsoid, where the principal curvatures are
\(a_1/a_j^2\), \(j = 2, 3, 4\), and the round sphere is the equality
case. It is checked in 40-digit arithmetic at the farthest point of
three random star-shaped hypersurfaces, each non-convex somewhere. The
products of (1) have \(\det\mathbb M \equiv 0\) symbolically, and Jung's
constant at \(n = 4\) is \(\sqrt{2/5}\) (\texttt{test\_345} P1--P4).

\textbf{Remark 3.4 (scope).}

\begin{itemize}
\tightlist
\item
  Theorem 3.2 is a statement in the \(C^2\) category. Below it the
  conclusion fails: \(C^{1,\alpha}\) isometric embeddings of the flat
  \(T^3\) and of \(S^2\times S^1\) into \(\mathbb R^4\) exist for
  \(\alpha < 1/7\) (Cao, Hirsch and Inauen 2025, after Nash and Kuiper).
  Where \(F\) is defined, it needs three derivatives of the metric. At
  \(C^{1,\alpha}\) regularity the immersion has no classical second
  fundamental form, so the Gauss equation behind Theorem 3.2 is not
  available, even when the induced metric is smooth. The two are
  different questions.
\item
  The argument is classical: it is the usual proof that a compact
  hypersurface of Euclidean space has a point of positive sectional
  curvature. What the reduction adds is that the conclusion becomes a
  condition on \(g\) alone.
\item
  Compactness cannot be dropped. The round cylinder
  \(S^2(r)\times\mathbb R \subset E^3\times\mathbb R\) has
  \(K = \mathrm{diag}(r^{-1}, r^{-1}, 0)\),
  \(\mathrm{adj}\,K = \mathbb M\) and \(\nabla K = 0\), and
  \(\det\mathbb M \equiv 0\).
\end{itemize}

\hypertarget{compact-realizations-in-mathcal-u}{%
\subsubsection{\texorpdfstring{3.2 Compact realizations in
\(\mathcal U\)}{3.2 Compact realizations in \textbackslash mathcal U}}\label{compact-realizations-in-mathcal-u}}

\textbf{Theorem 3.5.} \emph{Let \(\Sigma\) be closed and connected, and
let \(g \in \mathcal U\) be realizable, by \(x : \Sigma \to E^4\).
Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(K\) is definite everywhere, so \(\mathbb M > 0\): every
  sectional curvature of a principal plane is positive;}
\item
  \emph{\(\Sigma\) is orientable, \(x\) is an embedding onto the
  boundary of a compact strictly convex body, and the Gauss map is a
  diffeomorphism \(\Sigma \to S^3\). In particular \(\Sigma\) is
  diffeomorphic to \(S^3\);}
\item
  \emph{the realization is unique up to a rigid motion, and its second
  fundamental form is \(\pm\tilde K\);}
\item
  \emph{about any interior point of the body, \(x(\Sigma)\) is a radial
  graph over the unit sphere,
  \(g = \psi^*(\rho^2\gamma + d\rho\otimes d\rho)\) with \(\rho > 0\) a
  function on \(S^3\) and \(\psi\) a diffeomorphism.}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  \((\det K)^2 = \det\mathbb M > 0\), so no principal curvature vanishes
  anywhere. Whether \(K\) is definite does not depend on the choice of
  normal. The set where it is definite is open, by continuity. It is
  closed: at a limit of definite points the eigenvalues have one sign or
  vanish, and none vanishes. It contains a farthest point (Lemma 3.1).
  \(\Sigma\) is connected, so \(K\) is definite everywhere, and
  \(\mathbb M = \mathrm{adj}\,K > 0\).
\item
  Choose \(N\) locally so that \(K > 0\). The choices agree on overlaps,
  since \(K \neq 0\), so they define a global unit normal and \(\Sigma\)
  is orientable. The Gauss map then has Jacobian \(\det K > 0\). It is a
  local diffeomorphism of a closed manifold onto \(S^3\), hence a
  covering, hence a diffeomorphism, \(S^3\) being simply connected. A
  compact immersed hypersurface with positive definite second
  fundamental form is embedded as the boundary of a convex body
  (Hadamard 1897; Chern and Lashof 1958; do Carmo and Lima 1969).
\item
  By fact 2, \(K = \pm\tilde K\) at each point, with one sign throughout
  because \(K\) is definite. The fundamental theorem of hypersurfaces
  gives uniqueness of an immersion with prescribed \((g, K)\) on a
  connected manifold, up to a rigid motion. Replacing \(\tilde K\) by
  \(-\tilde K\) replaces \(N\) by \(-N\) and gives the same immersion.
\item
  A convex body is star-shaped about each interior point, and strict
  convexity makes every ray from it transverse to the boundary. The
  implicit function theorem then makes the radial function as regular as
  \(x\). \(\square\)
\end{enumerate}

\textbf{Theorem 3.6.} \emph{Let \(\Sigma\) be closed and connected, and
\(g \in \mathcal U\) of class \(C^k\), \(k \geq 3\). Then \(g\) is
realizable iff \(\Sigma\) is simply connected and \(F(g) = 0\). When it
is, the conclusions of Theorem 3.5 hold.}

\emph{Proof.} If \(g\) is realizable, \(\Sigma\) is diffeomorphic to
\(S^3\) by Theorem 3.5(2), and \(F(g) = 0\) by fact 2. Conversely, fact
3 gives a realization. \(\square\)

\textbf{Corollary 3.7.} \emph{A closed three-manifold not diffeomorphic
to \(S^3\) carries no realizable metric in \(\mathcal U\). In
particular:}

\begin{itemize}
\tightlist
\item
  \emph{no metric with \(\det\mathbb M > 0\) everywhere on a spherical
  space form \(S^3/\Gamma\), \(\Gamma \neq 1\), is realizable. That
  includes the round metric (for \(\mathbb{RP}^3\) this is {[}MA, Remark
  3.2{]}), the lens spaces and the Poincaré homology sphere;}
\item
  \emph{no metric with \(\det\mathbb M > 0\) everywhere on \(T^3\) or
  \(S^2\times S^1\) is realizable.}
\end{itemize}

\textbf{Remark 3.8 (what is classical, and what is not).}

\begin{itemize}
\tightlist
\item
  Every step of Theorem 3.5 after (1) is classical. The convexity,
  embedding and topology are Hadamard's theorem and its extensions
  (Hadamard 1897; van Heijenoort 1952; Chern and Lashof 1957, 1958;
  Sacksteder 1960; do Carmo and Lima 1969). Uniqueness is the
  fundamental theorem.
\item
  Those statements take an immersion, or a pair \((g, K)\), as their
  input. With the reduction of {[}MA{]} the hypotheses become conditions
  on \(g\) alone, checkable without exhibiting a second fundamental
  form:

  \begin{itemize}
  \tightlist
  \item
    \(\det\mathbb M > 0\) everywhere;
  \item
    \(\pi_1(\Sigma) = 1\);
  \item
    \(F(g) = 0\).
  \end{itemize}
\item
  Theorem 3.6 is the intrinsic form of Hadamard's theorem in this
  dimension. It needs no convexity hypothesis: convexity is forced.
\end{itemize}

\textbf{Remark 3.9 (what is left out).} Closed realizable metrics with
\(\det\mathbb M = 0\) somewhere exist, convex or not. A closed
realization that is not convex always has one, by Theorem 3.5, but the
converse fails: Example 6.2 at \(\varepsilon = 1/5\) is convex and
degenerate on its equator. The radial graphs
\(\rho = 1 + \varepsilon\cos2\chi\) are embedded for
\(0 \leq \varepsilon < 1\), and have \(\mathbb M\) indefinite on an
equatorial band once \(\varepsilon > 1/5\) (§6). On such a metric
Theorem 3.2 still gives \(\det\mathbb M > 0\) near the farthest point,
and the proof of Theorem 3.5(1) shows more:

\begin{itemize}
\tightlist
\item
  \emph{An indefinite region is separated from every farthest point by
  the degenerate locus} \(\{\det\mathbb M = 0\}\). Along the family,
  definiteness is lost exactly where, and when, \(\det K\) first
  vanishes: at the equator, at \(\varepsilon = 1/5\) (\texttt{test\_345}
  P5).
\item
  Closed manifolds whose metrics have \(\det\mathbb M\) vanishing on a
  proper subset are where neither \(F\) nor Theorem 3.2 decides. That is
  open (§9).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-homogeneous-geometries}{%
\subsection{4. The homogeneous
geometries}\label{the-homogeneous-geometries}}

Papers 3 and 5 decided the homogeneous geometries one at a time, from
tables. This section proves two theorems instead, and the tables become
checks.

\begin{itemize}
\tightlist
\item
  \emph{Globally} (§4.1). A realizable closed metric in \(\mathcal U\)
  with constant scalar curvature is round. Constant
  \(\mathbb M\)-eigenvalues force this, so every compact locally
  homogeneous realization is a round sphere.
\item
  \emph{Locally} (§4.2). A metric with constant
  \(\mathbb M\)-eigenvalues and \(\det\mathbb M > 0\) is realizable on
  no open set unless it has constant curvature. With the rank condition
  of {[}MA{]} on the degenerate locus, this decides every left-invariant
  metric on every three-dimensional Lie group.
\end{itemize}

\hypertarget{closed-realizations-with-a-constant-curvature-invariant}{%
\subsubsection{4.1 Closed realizations with a constant curvature
invariant}\label{closed-realizations-with-a-constant-curvature-invariant}}

Let \(x : \Sigma \to E^4\) be an immersion with unit normal \(N\). Write
\(s = x\cdot N\) for its support function and \(H_1 = \sigma_1/3\),
\(H_2 = \sigma_2/3\) for the normalised mean curvatures, so that the
unit sphere has \(s = H_1 = H_2 = 1\).

\textbf{Lemma 4.1 (the Minkowski--Hsiung formulas).} \emph{Let \(x\) be
a \(C^3\) immersion of a closed oriented three-manifold. Then}
\[\int_\Sigma(1 - H_1s)\,dV = 0, \qquad \int_\Sigma(H_1 - H_2s)\,dV = 0. \tag{4.1}\]

\emph{Proof.} Put \(f = \tfrac12\lvert x\rvert^2\). As in the proof of
Lemma 3.1, \(\nabla^2f = g - sK\), so \(\Delta f = 3(1 - H_1s)\), and
its integral vanishes. The first Newton tensor \(T_1 = \sigma_1g - K\)
{[}MA, §2.2{]} is divergence-free, since the contracted Codazzi equation
reads \(\mathrm{div}\,K = d\sigma_1\). Hence
\[\mathrm{div}(T_1\nabla f) = \langle T_1, \nabla^2f\rangle = \mathrm{tr}\,T_1 - s\,\mathrm{tr}(T_1K) = 2\sigma_1 - 2\sigma_2s = 6(H_1 - H_2s),\]
and its integral vanishes too. \(\square\)

These are Minkowski's integral formulas for \(k = 1, 2\), in the form
Hsiung (1954) gave them for hypersurfaces.

\textbf{Theorem 4.2.} \emph{Let \(\Sigma\) be closed and connected, and
let \(g \in \mathcal U\) be realizable. Suppose that the scalar
curvature \(R\) is constant, or that}
\[\mathrm{tr}\,\tilde K = \frac{\mathrm{tr}\,\mathrm{adj}\,\mathbb M}{\sqrt{\det\mathbb M}}\]
\emph{is constant. Then \(g\) has constant curvature, \(\Sigma\) is
diffeomorphic to \(S^3\), and the realization is a round sphere.}

\emph{Proof.} By Theorem 3.5, \(K\) is definite. Choose \(N\) so that
\(K > 0\). Then \(K = \tilde K\), since \(\tilde K > 0\) when
\(\mathbb M > 0\). Also by Theorem 3.5, \(x\) embeds \(\Sigma\) as the
boundary of a strictly convex body. Put the origin inside it, so that
\(s > 0\). With \(K > 0\) both \(H_1\) and \(H_2\) are positive, and
Newton's inequality reads
\[H_1^2 - H_2 = \frac1{18}\sum_{i<j}(k_i - k_j)^2 \;\geq\; 0, \tag{4.2}\]
with equality exactly at umbilic points.

\emph{If \(\mathrm{tr}\,\tilde K = 3H_1\) is constant}, the first
formula of (4.1) gives \(\int s = \lvert\Sigma\rvert/H_1\). The second,
with (4.2), gives
\[H_1\lvert\Sigma\rvert = \int H_2s \;\leq\; H_1^2\int s = H_1\lvert\Sigma\rvert.\]
So \(H_2 = H_1^2\) wherever \(s > 0\), which is everywhere.

\emph{If \(R = 2\sigma_2 = 6H_2\) is constant}, the second formula gives
\(\int s = H_2^{-1}\int H_1\). The first, with \(H_1 \geq \sqrt{H_2}\)
from (4.2), gives
\[\lvert\Sigma\rvert = \int H_1s \;\geq\; \sqrt{H_2}\int s = \int\frac{H_1}{\sqrt{H_2}} \;\geq\; \lvert\Sigma\rvert.\]
So \(H_1 = \sqrt{H_2}\) everywhere.

Either way \(x\) is umbilic, \(K = \kappa g\). The contracted Codazzi
equation gives \(d\kappa = 3\,d\kappa\), so \(\kappa\) is constant. Then
\(dN = \kappa\,dx\), so \(x - N/\kappa\) is constant, \(x(\Sigma)\) lies
on a sphere of radius \(1/\kappa\), and \(g\) has constant curvature
\(\kappa^2\). \(\square\)

In words: on a closed manifold, the round metric is the only realizable
metric in \(\mathcal U\) of constant scalar curvature.

\textbf{Corollary 4.3 (compact homogeneous realizations).} \emph{Let
\(\Sigma\) be closed and connected, and let the eigenvalues of
\(\mathbb M\) be constant on \(\Sigma\), as they are when \(g\) is
locally homogeneous. If \(g\) is realizable, then \((\Sigma, g)\) is
isometric to a round three-sphere, and its realization is a round
sphere.}

\emph{Proof.} At a farthest point every principal curvature is at least
\(1/R\) (Lemma 3.1), so every eigenvalue \(k_jk_l\) of \(\mathbb M\) is
at least \(R^{-2}\). The eigenvalues are the same at every point, so
\(\mathbb M > 0\) everywhere and \(g \in \mathcal U\). The scalar
curvature \(R = 2\,\mathrm{tr}\,\mathbb M\) is constant. Theorem 4.2
applies. \(\square\)

\textbf{Remark 4.4 (sources and scope).}

\begin{itemize}
\tightlist
\item
  Theorem 4.2 is classical once the hypersurface is known to be convex.
  A closed convex hypersurface with constant \(H_1\) or constant \(H_2\)
  is a sphere (Hsiung 1954; Liebmann 1899 for surfaces). Without
  convexity, the embedded cases are Alexandrov's theorem (1958) and
  Ros's (1987). Here the hypotheses are on \(g\) alone, and convexity is
  forced by Theorem 3.5.
\item
  The independent audit of paper 5 proved Corollary 4.3 for locally
  homogeneous metrics, finishing with Alexandrov's theorem or Segre's
  classification. Corollary 4.3 also follows from Tsukada's local
  classification (Remark 4.8) together with Corollary 3.3. The route
  above uses only the divergence theorem and the Codazzi equation, at
  the regularity of §2.
\item
  Corollary 4.3 needs no list and no simple-connectivity hypothesis. It
  covers every locally homogeneous metric on every closed
  three-manifold: the compact quotients of all eight Thurston geometries
  with any locally homogeneous metric, not only the model ones; the
  Berger spheres; the spherical space forms. Its hypothesis, constancy
  of the Ricci eigenvalues, is curvature homogeneity in this dimension,
  which is weaker than local homogeneity.
\end{itemize}

\hypertarget{the-local-statement}{%
\subsubsection{4.2 The local statement}\label{the-local-statement}}

On a non-compact domain there is no farthest point, and
\(\det\mathbb M\) can have either sign. Where it is negative, nothing is
realizable {[}MA, Theorem A(1){]}. Where it is positive, Segre's
classification decides.

\textbf{Theorem 4.5.} \emph{Let \(g\) be a smooth metric on a connected
open set \(U\), with \(\det\mathbb M > 0\) and the eigenvalues of
\(\mathbb M\) constant on \(U\). If some open subset of \(U\) admits an
isometric immersion into \(E^4\), then \(\mathbb M = c\,\mathrm{Id}\) on
\(U\) for a constant \(c > 0\). So \(g\) has constant curvature \(c\),
and every such immersion is an open piece of a round sphere of radius
\(c^{-1/2}\).}

\emph{Proof.} Let \(x\) realize a connected open \(V \subset U\). By
fact 2, \(K = \pm\tilde K\) on \(V\), with one sign because \(\det K\)
does not vanish. So \(K\) is smooth, and so is \(x\), since its
Gauss--Weingarten system then has smooth coefficients. The principal
curvatures \(\kappa_i = \sqrt{\det\mathbb M}/m_i\) are constant and
nonzero, so \(x(V)\) is an isoparametric hypersurface. Let its distinct
principal curvatures be \(\kappa_1, \ldots, \kappa_q\), with
multiplicities \(n_i\). If \(q \geq 2\), Cartan's identity for
isoparametric hypersurfaces of Euclidean space (Cartan 1938; Cecil and
Ryan 2015, Ch. 3) gives, for each \(i\),
\[\sum_{j\neq i} n_j\,\frac{\kappa_i\kappa_j}{\kappa_i - \kappa_j} = 0.\]
Reverse \(N\) if necessary so that some \(\kappa\) is positive, and let
\(\kappa_i\) be the smallest positive one. If \(\kappa_j > \kappa_i\),
the term is negative: its numerator is positive and its denominator
negative. If \(\kappa_j < 0\), the term is negative: its numerator is
negative and its denominator positive. No \(\kappa_j\) is zero or lies
in \((0, \kappa_i)\). So the sum is negative, a contradiction. Hence
\(q = 1\). Then \(x\) is umbilic with constant \(\kappa\), \(x(V)\) is a
piece of a sphere of radius \(1/\lvert\kappa\rvert\), and
\(\mathbb M = \mathrm{adj}\,K = \kappa^2\,\mathrm{Id}\) on \(V\). The
eigenvalues are constant, so \(\mathbb M = \kappa^2\,\mathrm{Id}\) on
\(U\). A three-metric with \(\mathbb M = c\,\mathrm{Id}\) is Einstein,
\(\mathrm{Ric} = 2cg\), and so has constant curvature \(c\). \(\square\)

This is Segre's theorem (1938), with the two lines that use
\(\det K \neq 0\) written out. The Euclidean isoparametric hypersurfaces
are pieces of hyperplanes, spheres and spherical cylinders, and only the
sphere has no zero principal curvature. Theorem 4.5 is also contained in
Tsukada's classification of curvature-homogeneous hypersurfaces of
Euclidean space (Tsukada 1988; see also Ge and Zhao 2026). In dimension
three such a hypersurface is flat, an open piece of a round sphere, or a
product immersion of \(S^2(c)\times\mathbb R\) or
\(H^2(-c)\times\mathbb R\). The proof above uses only the reduction of
{[}MA{]} and Segre's theorem.

\textbf{Corollary 4.6 (left-invariant metrics).} \emph{A left-invariant
metric on a three-dimensional Lie group is realizable on some open set
iff it is flat, has constant positive curvature, or is locally isometric
to \(H^2(-c)\times\mathbb R\). So none of the following is realizable on
any open set: a left-invariant metric on Nil, on \(\mathrm{Sol}\) or on
\(\widetilde{SL}_2(\mathbb R)\); a non-round one on \(SU(2)\); a
non-flat one on \(\widetilde E(2)\); one on a non-unimodular group,
unless it is locally isometric to \(H^2\times\mathbb R\).}

\emph{Proof.} In a left-invariant orthonormal frame \(\mathbb M\) is
constant. If \(\det\mathbb M < 0\), the gate excludes \(g\). If
\(\det\mathbb M > 0\), Theorem 4.5 leaves only constant positive
curvature. If \(\det\mathbb M = 0\), a realization needs
\(\mathrm{rank}\,\mathbb M \leq 1\) {[}MA, Proposition 8.2(1){]}. There
are two cases.

\begin{itemize}
\tightlist
\item
  \emph{Unimodular groups.} In a Milnor frame,
  \([e_j, e_k] = \lambda_ie_i\) cyclically, \(\mathbb M\) is diagonal
  with entries
  \(m_i = \mu_i(\mu_j + \mu_k) - \mu_j\mu_k = \mu_i\lambda_i - \mu_j\mu_k\),
  where
  \(\mu_i = \tfrac12(\lambda_1 + \lambda_2 + \lambda_3) - \lambda_i\)
  (Milnor 1976). If \(m_1 = m_2 = 0\), their difference gives
  \(\mu_3(\mu_1 - \mu_2) = 0\) and their sum gives \(\mu_1\mu_2 = 0\).
  Both cases give \(m_3 = 0\). So \(\mathbb M = 0\), and
  \(\mathrm{Ric} = 0\): the metric is flat.
\item
  \emph{Non-unimodular groups.} Rotate the frame so that
  \([e_i, e_j] = \epsilon_{ijl}n^{lk}e_k + a_ie_j - a_je_i\) with
  \(a = (a, 0, 0)\), \(a \neq 0\), and
  \(n = \mathrm{diag}(0, n_2, n_3)\) (the Ellis--MacCallum form, used in
  \texttt{test\_215}). Then \(m_{11} = (n_2 - n_3)^2/4 - a^2\). If
  \(m_{11} \neq 0\), rank at most one would force the lower \(2\times2\)
  block to vanish. It cannot: its off-diagonal entry is
  \(a(n_3 - n_2)\), which vanishes only at \(n_2 = n_3\), and there the
  block is \(-a^2\,\mathrm{Id}\). So \(n_3 - n_2 = 2\varepsilon a\) with
  \(\varepsilon = \pm1\), and the lower \(2\times2\) block then has
  determinant \(-4a^2(n_2 + \varepsilon a)^2\). So rank one forces
  \((n_2, n_3) = (-\varepsilon a, \varepsilon a)\). There \(\mathbb M\)
  has eigenvalues \((0, 0, -4a^2)\), and its unit eigenvector \(v\) for
  \(-4a^2\) is parallel. By de Rham's theorem the metric is locally a
  product of a line, along \(v\), with a surface of curvature \(-4a^2\).
\end{itemize}

Conversely, a flat metric is realized locally by a hyperplane, one of
constant curvature \(c > 0\) by a piece of a sphere, and
\(H^2(-c)\times\mathbb R\) by the product of a line with a piece of a
surface of curvature \(-c\) in \(E^3\). \(\square\)

Corollary 4.6 is the classification of Agaoka and Hashinaga (2017), who
obtained it from the Gauss equation and its first covariant derivative.
Their list is the abelian algebra with any inner product, the Euclidean
motions with the flat metric, \(\mathfrak{so}(3)\) with the round
metric, and the algebra of \(H^2\times\mathbb R\). Here it follows from
Theorem 4.5 and the rank condition. On \(SU(2)\), Proposition 5.21 adds
that a non-round left-invariant metric in \(\mathcal U\) is not even
conformally immersible in \(E^4\).

\textbf{Corollary 4.7 (locally homogeneous metrics, nondegenerate).}
\emph{A locally homogeneous metric with \(\det\mathbb M \neq 0\) is
realizable on some open set iff it has constant positive curvature.}

\emph{Proof.} The sign of \(\det\mathbb M\) is constant. If it is
negative, the gate applies; if positive, Theorem 4.5. \(\square\)

\textbf{Remark 4.8 (what is left, and what this replaces).}

\begin{itemize}
\tightlist
\item
  A degenerate locally homogeneous metric can be realizable only if
  \(\mathrm{rank}\,\mathbb M \leq 1\). Besides the flat metrics this
  includes \(H^2\times\mathbb R\) and \(S^2\times\mathbb R\), and both
  are realizable on open sets. The second carries no simply transitive
  group, so Corollary 4.6 does not see it. By Tsukada's classification,
  the curvature-homogeneous three-metrics that are realizable on some
  open set, homogeneous or not, are exactly four kinds: flat, round,
  \(S^2\times\mathbb R\) and \(H^2\times\mathbb R\).
\item
  Corollary 4.6 contains the exclusion of the non-unimodular Bianchi
  types, which paper 3 listed as open and \texttt{test\_215} proved by
  direct algebra (§4.4), and the Berger family's obstruction (Example
  4.11).
\item
  On \(\{\det\mathbb M > 0\}\) a realization is rigid (fact 2 and the
  fundamental theorem). So every local isometry of \(g\) extends to a
  rigid motion, and a locally homogeneous realization there is
  extrinsically homogeneous.
\end{itemize}

\hypertarget{the-thurston-geometries-as-checks}{%
\subsubsection{4.3 The Thurston geometries, as
checks}\label{the-thurston-geometries-as-checks}}

Table 1 gives each model geometry with its standard metric. Corollary
4.3 settles the last column for all eight at once; the table shows, in
each column, the cheapest argument that decides it.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}@{}}
\caption{The eight Thurston geometries with their standard
metrics.}\tabularnewline
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
geometry
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mathbb M\) (eigenvalues)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\det\mathbb M\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
on an open set
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
as a complete hypersurface
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
compact quotients
\end{minipage} \\
\midrule\noalign{}
\endfirsthead
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
geometry
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mathbb M\) (eigenvalues)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\det\mathbb M\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
on an open set
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
as a complete hypersurface
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
compact quotients
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(S^3\), Milnor \((1,1,1)\) & \((\tfrac14, \tfrac14, \tfrac14)\) &
\(\tfrac1{64}\) & spheres only (Thm 4.5) & the round sphere & \(S^3\)
itself only (Cor. 3.7) \\
\(E^3\) & \((0, 0, 0)\) & \(0\) & yes & yes (hyperplane) & none (Cor.
3.3) \\
\(H^3\), curvature \(-1\) & \((-1, -1, -1)\) & \(-1\) & no (gate) & no &
none (gate) \\
\(S^2\times\mathbb R\), unit \(S^2\) & \((0, 0, 1)\) & \(0\) & yes & yes
(round cylinder) & none (Cor. 3.3) \\
\(H^2\times\mathbb R\), curvature \(-1\) & \((0, 0, -1)\) & \(0\) & yes
& no (Prop. 4.10) & none (Cor. 3.3) \\
\(\widetilde{SL}_2(\mathbb R)\), Milnor \((1,1,-1)\) &
\((\tfrac14, \tfrac14, -\tfrac74)\) & \(-\tfrac7{64}\) & no (gate) & no
& none (gate) \\
Nil, Milnor \((1,0,0)\) & \((-\tfrac34, \tfrac14, \tfrac14)\) &
\(-\tfrac3{64}\) & no (gate) & no & none (gate) \\
\(\mathrm{Sol}\), Milnor \((1,-1,0)\) & \((-1, -1, 1)\) & \(1\) & no
(Thm 4.5; Ex. 4.9) & no & none (Thm 4.5) \\
\end{longtable}

\emph{The Milnor-frame rows.} With
\(m_i = \mu_i\lambda_i - \mu_j\mu_k\):

\begin{itemize}
\tightlist
\item
  \(S^3\) \((1,1,1)\) has \(\mu = (\tfrac12, \tfrac12, \tfrac12)\) and
  \(\mathbb M = \tfrac14\,\mathrm{Id}\);
\item
  \(\widetilde{SL}_2\) \((1,1,-1)\) has
  \(\mu = (-\tfrac12, -\tfrac12, \tfrac32)\) and
  \(\mathbb M = \mathrm{diag}(\tfrac14, \tfrac14, -\tfrac74)\);
\item
  Nil \((1,0,0)\) has \(\mu = (-\tfrac12, \tfrac12, \tfrac12)\) and
  \(\mathbb M = \mathrm{diag}(-\tfrac34, \tfrac14, \tfrac14)\), so
  \(\det\mathbb M = -3/64\);
\item
  \(\mathrm{Sol}\) \((1,-1,0)\) has \(\mu = (-1, 1, 0)\) and
  \(\mathbb M = \mathrm{diag}(-1, -1, 1)\).
\end{itemize}

Every left-invariant metric on Nil is homothetic, up to automorphism, to
the one shown (Milnor 1976). The other groups carry families of metrics,
which Corollary 4.6 decides at once.

\textbf{Remark (scale).} Under \(g \mapsto c^2g\), \(\det\mathbb M\)
scales by \(c^{-6}\), so its sign is invariant under homothety. It is
not invariant under the anisotropic changes that move between
left-invariant metrics: the Berger sphere at \(r = 6/5\) has
\(\det\mathbb M < 0\). Corollaries 4.3 and 4.6 make no use of a
normalisation.

\textbf{Example 4.9 (\(\mathrm{Sol}\), explicitly).} Take
\(ds^2 = e^{2z}dx^2 + e^{-2z}dy^2 + dz^2\). The nonzero Christoffel
symbols are
\[\Gamma^x{}_{xz} = 1, \qquad \Gamma^y{}_{yz} = -1, \qquad \Gamma^z{}_{xx} = -e^{2z}, \qquad \Gamma^z{}_{yy} = e^{-2z},\]
with \(\mathrm{Ric} = \mathrm{diag}(0, 0, -2)\),
\(\mathbb M = \mathrm{diag}(-1, -1, 1)\), \(\det\mathbb M = 1\) and
\(\tilde K_{ab} = \mathrm{diag}(-e^{2z}, -e^{-2z}, 1)\). The Gauss
equation holds; Codazzi fails. The nonzero components of
\(\mathrm{Cod}\,\tilde K\) are
\[C_{xzx} = -C_{zxx} = 2e^{2z}, \qquad C_{yzy} = -C_{zyy} = -2e^{-2z}.\]
The sum of the squares of these coordinate components is \(16\cosh4z\).
That is not a norm. The invariant norm is
\[\lvert\mathrm{Cod}\,\tilde K\rvert_g^2 = g^{aa'}g^{bb'}g^{cc'}C_{abc}C_{a'b'c'} = 16,\]
and in a left-invariant orthonormal frame the components are constants
of modulus \(2\). The residual is nowhere zero, so no open subset of
\(\mathrm{Sol}\) is realizable. This is the case of Theorem 4.5 in which
every cheaper test is silent: the gate passes, \(\mathbb M\) is
indefinite, so no convexity argument applies, and Chern--Lashof bounds
only closed realizations.

The coordinate pipeline that produced these components was run on two
positive controls. On the unit \(S^3\) in hyperspherical coordinates it
returns \(\mathbb M = \mathrm{Id}\) and zero residual. Paper 3 (Remark
4.2) recorded that such a pipeline can leave a spurious trigonometric
remainder, which only trigonometric expansion removes. On the Flamm
metric of {[}MA, Example 3.3{]} it returns
\(\mathbb M = \mathrm{diag}(2m, -m, -m)/\rho^3\), the known
\(\tilde K\), and zero residual. That metric is realizable,
inhomogeneous, and has \(\det\mathbb M > 0\) with \(\mathbb M\)
indefinite, like \(\mathrm{Sol}\). A second, independent computation in
the Lie algebra gives the same invariant norm.

\textbf{Proposition 4.10 (the product geometries).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(E^3\) and \(S^2(\rho)\times\mathbb R\) are realizable as
  complete hypersurfaces, by a hyperplane and by the round cylinder
  (Remark 3.4).}
\item
  \emph{\(H^2(-c)\times\mathbb R\) is realizable on open sets, but the
  complete \(H^2(-c)\times\mathbb R\) admits no isometric \(C^3\)
  immersion into \(E^4\).}
\end{enumerate}

\emph{Proof of (2).} Open sets: Corollary 4.6. Suppose
\(F : H^2\times\mathbb R \to E^4\) is an isometric immersion.
\(\mathbb M\) has rank one, with image spanned by \(\partial_t\). So
\(K\) has rank two {[}MA, Proposition 8.2(1){]}, and
\(K\,\mathrm{adj}\,K = (\det K)\,\mathrm{Id} = 0\) puts the image of
\(\mathrm{adj}\,K = \mathbb M\) inside \(\ker K\). Hence
\(\ker K = \mathrm{span}\,\partial_t\). The field \(\partial_t\) is
parallel, so by the Gauss formula
\[D_X\big(dF(\partial_t)\big) = dF(\nabla_X\partial_t) - K(X, \partial_t)N = 0,\]
and \(dF(\partial_t) = v\) is a constant unit vector. Then
\(F(p, t) = f(p) + tv\) with \(f = F(\cdot, 0)\). Since
\(dF(X)\cdot v = g(X, \partial_t) = 0\) for \(X\) tangent to \(H^2\),
\(f\) is an isometric immersion of the complete \(H^2(-c)\) into a
hyperplane orthogonal to \(v\). Hilbert's theorem (1901; Efimov 1964 for
\(C^2\) immersions) forbids it. \(\square\)

\hypertarget{families-as-checks}{%
\subsubsection{4.4 Families, as checks}\label{families-as-checks}}

\textbf{Example 4.11 (the Berger spheres).} On \(SU(2)\) take the Milnor
constants \((1/r, 1/r, r)\): the metric \(\mathrm{diag}(1, 1, r^2)\) in
the frame of the round \((1,1,1)\). Then
\[\mathbb M = \mathrm{diag}\Big(\frac{r^2}4, \frac{r^2}4, 1 - \frac{3r^2}4\Big), \qquad \det\mathbb M = \frac{r^4(4 - 3r^2)}{64}.\]
For \(0 < r < 2/\sqrt3\), \(\mathbb M > 0\) and the gate passes. The
nonzero components of \(\mathrm{Cod}(\mathrm{adj}\,\mathbb M)\) are
\[C_{123} = -\frac{r^3(r^2 - 1)}4, \qquad C_{132} = -\frac{r^3(r^2 - 1)}8, \qquad C_{231} = \frac{r^3(r^2 - 1)}8,\]
and
\(F(g) = (\det\mathbb M)^{-1/2}\,\mathrm{Cod}(\mathrm{adj}\,\mathbb M)\),
since \(\mathbb M\) is constant in the frame. So \(F = 0\) iff
\(r = 1\). At \(r = 2/\sqrt3\), \(\mathbb M\) has rank two, which is
never an adjugate. Beyond it, \(\det\mathbb M < 0\). The whole family is
decided in closed form, with the round sphere its only realizable
member. This is the audit's P5-X02 and an instance of Theorem 4.5.

\textbf{Remark 4.12 (three more families).}

\begin{itemize}
\tightlist
\item
  \emph{Bianchi IX by linear algebra.} In a Milnor frame with
  \(\lambda_i > 0\), the Codazzi equation for a constant diagonal
  \(K = \mathrm{diag}(k_1, k_2, k_3)\) is linear in \(k\). Every
  \(2\times2\) minor of its matrix is \(\pm H/4\), where
  \[H = \lambda_1^2 + \lambda_2^2 + \lambda_3^2 - 2(\lambda_1\lambda_2 + \lambda_1\lambda_3 + \lambda_2\lambda_3) = -\textstyle\prod(\pm\sqrt{\lambda_1} \pm \sqrt{\lambda_2} \pm \sqrt{\lambda_3}),\]
  the product being Heron's over the four sign patterns with at most one
  minus. Where \(H \neq 0\) the kernel is \(k_1 = k_2 = k_3\). So
  \(\tilde K\), hence \(\mathbb M\), must be scalar, which forces
  \(\lambda_1 = \lambda_2 = \lambda_3\). Where \(H = 0\),
  \(R = -H/2 = 0\) and \(\det\mathbb M < 0\), so the gate has already
  excluded it (\texttt{test\_302}).
\item
  \emph{\(\widetilde E(2)\) and \(E(1,1)\).} For
  \(\lambda = (\lambda_1, \lambda_2, 0)\),
  \[R = -\frac{(\lambda_1 - \lambda_2)^2}2, \qquad \det\mathbb M = -\frac{(\lambda_1 - \lambda_2)^4(3\lambda_1 + \lambda_2)(\lambda_1 + 3\lambda_2)}{64}.\]
  On \(\widetilde E(2)\), \(\lambda_1, \lambda_2 > 0\), so every
  non-flat metric has \(\det\mathbb M < 0\). Paper 3's Remark 3.2 said
  only that \(\det\mathbb M \neq 0\) in general. On \(E(1,1)\), the
  group of \(\mathrm{Sol}\) with \(\lambda_1 > 0 > \lambda_2\),
  \(\det\mathbb M > 0\) exactly on the wedge
  \(-3\lambda_1 < \lambda_2 < -\lambda_1/3\). That wedge contains the
  standard metric, and Theorem 4.5 excludes all of it. On the boundary
  lines \(\mathbb M\) has rank two.
\item
  \emph{The non-unimodular types} (\texttt{test\_215}). In the frame of
  Corollary 4.6, with
  \[P = 2a - n_2 + n_3, \quad Q = 2a + n_2 - n_3, \quad S = 4a^2 - 3n_2^2 + 2n_2n_3 + n_3^2, \quad T = 4a^2 + n_2^2 + 2n_2n_3 - 3n_3^2,\]
  one has \(\det\mathbb M = -PQST/64\). At \(n_2 = n_3\),
  \(\det\mathbb M = -a^6 < 0\), so \(\det\mathbb M > 0\) forces
  \(n_2 \neq n_3\), and also \(PQ \neq 0\). Every component of
  \(\mathrm{Cod}(\mathrm{adj}\,\mathbb M)\) carries the factor
  \(n_2 - n_3\), and \(C_{231} = -(n_2 - n_3)^2(n_2 + n_3)PQ/8\). So on
  \(\det\mathbb M > 0\), \(C_{231} = 0\) forces \(n_3 = -n_2\). There
  \(C_{122} = 4an_2^2(n_2^2 - a^2)\) and
  \(\det\mathbb M = -(a^2 - n_2^2)^3\), so \(\det\mathbb M > 0\) gives
  \(a^2 < n_2^2\) and \(C_{122} \neq 0\).
\end{itemize}

\emph{Checks} (\texttt{test\_346}, 22 checks).

\begin{itemize}
\tightlist
\item
  P1: the Lie-algebra engine, written from Koszul's formula, against
  Milnor's formula, and the Milnor rows of Table 1.
\item
  P2: Example 4.9 in coordinates and in the Lie algebra, with both
  positive controls.
\item
  P3: (4.1) on a convex and an indefinite radial graph, in 40-digit
  quadrature, and the identity (4.2).
\item
  P4: Example 4.11 and the remark on scale.
\item
  P5--P6: Remark 4.12, first two items.
\item
  P7: the degenerate case of Corollary 4.6.
\item
  P8: Remark 4.12, third item.
\item
  P9: Theorem 4.5 on 500 random left-invariant metrics in exact rational
  arithmetic, in randomly rotated frames. 279 have
  \(\det\mathbb M > 0\), and every one has
  \(\mathrm{Cod}(\mathrm{adj}\,\mathbb M) \neq 0\) exactly; a near-round
  family shows the residual vanishing linearly.
\item
  P10: Proposition 4.10's algebra and the round cylinder.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{total-absolute-curvature}{%
\subsection{5. Total absolute
curvature}\label{total-absolute-curvature}}

The functional \[J(g) = \int_\Sigma\sqrt{\det\mathbb M}\;dV_g\] is
defined for every metric with \(\det\mathbb M \geq 0\), and on any
realization it equals the total absolute curvature
\(\int\lvert\det K\rvert\,dV\) (fact 1). It is scale invariant:
\(\det\mathbb M\) scales as \(c^{-6}\) under \(g \mapsto c^2g\), and
\(dV\) as \(c^3\). In Lorentzian signature its analogue, the Einstein
volume of a negatively curved metric, is non-decreasing along the
cross-curvature flow and stationary there exactly at the metrics that
embed in Minkowski space (Bryan, Ivaki and Scheuer 2019). This section
records what \(J\) certifies on a closed manifold (§5.1), its second
variation at the round sphere (§5.2), the conformal directions, on which
that variation is silent (§5.3), and the conformal path of {[}MA,
Proposition 6.3{]} (§5.4).

\hypertarget{signed-against-unsigned}{%
\subsubsection{5.1 Signed against
unsigned}\label{signed-against-unsigned}}

\textbf{Proposition 5.1.} \emph{Let \(x : \Sigma \to E^4\) realize a
closed metric \(g\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{If \(\Sigma\) is oriented, with unit normal \(N\), then
  \(\int\det K\,dV = 2\pi^2\deg\nu\). This is topological: it does not
  change under a regular homotopy of \(x\).}
\item
  \emph{\(J(g) = \int\lvert\det K\rvert\,dV \geq 2\pi^2\), with equality
  iff \(x\) is an embedding onto a convex hypersurface.}
\item
  \emph{If \(g \in \mathcal U\), then \(J(g) = 2\pi^2\).}
\end{enumerate}

\emph{Proof.} (1) is (2.1). (2) is fact 1 with Chern and Lashof's
theorem, in the normalisation of §2.2. (3) By Theorem 3.5, \(K\) is
definite and the Gauss map is a diffeomorphism. So \(\det K\) has one
sign, and \(J = \lvert\int\det K\rvert = 2\pi^2\). \(\square\)

\textbf{Corollary 5.2 (what \(J\) certifies).} \emph{Let \(\Sigma\) be
closed, and let \(\det\mathbb M \geq 0\) everywhere.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{If \(J(g) < 2\pi^2\), then \(g\) is not realizable.}
\item
  \emph{If \(g \in \mathcal U\) and \(J(g) \neq 2\pi^2\), then \(g\) is
  not realizable.}
\end{enumerate}

Paper 2 stated only (1). On \(\mathcal U\) the test is two-sided,
although no metric in \(\mathcal U\) on \(S^3\) with \(J > 2\pi^2\) is
known (Remark 5.9). On other manifolds \(J\) is unbounded on
\(\mathcal U\): a compact quotient of \(\mathrm{Sol}\) has
\(\det\mathbb M\) constant and positive, and \(J\) multiplies by the
degree of a finite cover.

\textbf{Example 5.3 (corrugation: signed against unsigned).} A
hypersurface of revolution \((\rho(\sigma)\,\omega, z(\sigma))\),
\(\omega \in S^2\), with profile parametrised by arclength and turning
angle \(\psi\) (\(\rho' = \cos\psi\), \(z' = \sin\psi\)), carries the
metric \(d\sigma^2 + \rho^2\hat\gamma\). Its principal curvatures are
\(\psi'\) (meridian) and \(\sin\psi/\rho\) (twice). From the metric
alone,
\[\mathbb M = \mathrm{diag}\Big(\frac{1 - \rho'^2}{\rho^2}, -\frac{\rho''}{\rho}, -\frac{\rho''}{\rho}\Big), \qquad \sqrt{\det\mathbb M}\;\rho^2 = \sin^2\psi\,\lvert\psi'\rvert.\]
So the signed integral is \(4\pi\int\sin^2\psi\,\psi'\,d\sigma\), which
is \(2\pi^2\) whenever \(\psi\) runs from \(0\) to \(\pi\), and \(J\) is
\(4\pi\int\sin^2\psi\,\lvert\psi'\rvert\,d\sigma\). Take
\(\psi = \sigma + A\sin2k\sigma\) on \([0, \pi]\), with \(k \geq 2\) an
integer. The profile closes for every amplitude, by the symmetry
\(\psi(\pi - \sigma) = \pi - \psi(\sigma)\), which also gives
\(\rho(\pi - \sigma) = \rho(\sigma)\). It stays off the axis in between
whenever \(\lvert A\rvert < 2/\pi\): since
\(\lvert\cos\psi - \cos\sigma\rvert \leq \lvert A\rvert\),
\(\rho(\sigma) \geq \sin\sigma - \lvert A\rvert\sigma > 0\) on
\((0, \pi/2]\). It then gives an immersed \(S^3\). Every amplitude used
below has \(\lvert A\rvert \leq 0.4\).

\begin{itemize}
\tightlist
\item
  The signed integral is \(2\pi^2\) at every amplitude.
\item
  \(J = 2\pi^2\) exactly while \(2k\lvert A\rvert \leq 1\), when
  \(\psi\) is monotone and the hypersurface convex.
\item
  Beyond that \(J > 2\pi^2\): \(J/2\pi^2 = 1.0494\ldots\) at
  \(2kA = 6/5\), for \(k = 2\) and \(k = 3\) alike.
\end{itemize}

These realizations have \(\det\mathbb M = 0\) on the spheres where
\(\psi' = 0\), so they lie outside \(\mathcal U\), as Proposition 5.1(3)
requires. In the other direction, \(J\) cannot see shape within the
convex class: every closed hypersurface of revolution with monotone
\(\psi\) has \(J = 2\pi^2\).

\textbf{Example 5.4 (the Berger spheres again).} With the normalisation
of Example 4.11, the round \((1,1,1)\) metric has radius 2 and volume
\(16\pi^2\), and the Berger metric has volume \(16\pi^2r\). So
\[J = 2\pi^2r^3\sqrt{4 - 3r^2}, \qquad 0 < r \leq 2/\sqrt3,\] whose only
critical point is the maximum \(r = 1\). Corollary 5.2 alone therefore
excludes every non-round Berger metric in \(\mathcal U\), independently
of the Codazzi computation of Example 4.11.

\emph{Checks} (\texttt{test\_347}, 8 checks): the reduction,
intrinsically from the metric and extrinsically from the embedding, for
arbitrary profiles; the corrugated family at seven amplitudes, in
40-digit quadrature; Example 5.4; and scale invariance. The axis bound
is sampled for \(k \in \{2, 3, 5, 8\}\) up to \(\lvert A\rvert = 0.63\)
(\texttt{test\_353} P3).

\hypertarget{the-second-variation-at-the-round-sphere}{%
\subsubsection{5.2 The second variation at the round
sphere}\label{the-second-variation-at-the-round-sphere}}

Write \[J(\gamma + th) = 2\pi^2 + t\,J'(h) + t^2\,Q(h) + O(t^3).\] \(Q\)
is the Taylor coefficient, half the second derivative. The TT levels are
labelled as in {[}MA, §2.6{]}: at level \(n \geq 3\) the rough Laplacian
has eigenvalue \(\mu_n = n^2 - 3\). Every symmetric 2-tensor decomposes
as \(h = h^{TT} + u\gamma + L_Y\gamma\), with \(h^{TT}\)
transverse-traceless (York 1973). We write \(h_n\) for the level-\(n\)
part of \(h^{TT}\).

\textbf{Theorem 5.5.} \emph{At the unit round metric \(\gamma\) on
\(S^3\):}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(J'(h) = 0\) for every \(h\);}
\item
  \emph{\(Q(h) = Q(h^{TT})\), and}
  \[Q(h^{TT}) = -\frac1{16}\sum_{n\geq3}(\mu_n + 2)(\mu_n + 3)\,\lVert h_n\rVert^2 = -\frac1{16}\big\langle h^{TT}, (\Delta - 2)(\Delta - 3)h^{TT}\big\rangle,\]
  \emph{with \(\Delta = -\nabla^*\nabla\);}
\item
  \emph{so \(Q \leq 0\), and \(Q(h) = 0\) iff \(h^{TT} = 0\). The
  radical of \(Q\) is the sum of the conformal and the Lie directions,
  which is \(\ker DF_\gamma\) {[}MA, Theorem E(1){]}. The sum is not
  direct: for a first harmonic \(f\),
  \(L_{\nabla f}\gamma = -2f\gamma\).}
\end{enumerate}

\emph{Proof.} (1) \(J\) is invariant under the isometries of \(\gamma\),
so \(J'\) is an \(SO(4)\)-invariant linear functional. It vanishes on
every non-trivial irreducible summand of the symmetric 2-tensors, and
the only trivial summand is spanned by \(\gamma\). Scale invariance
gives \(J'(\gamma) = 0\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Let \(B\) be the symmetric bilinear form of \(Q\). It is
  \(SO(4)\)-invariant. Write \(SO(4) = (SU(2)\times SU(2))/\{\pm1\}\),
  and the irreducible summands as \((j_1, j_2)\).
\end{enumerate}

\begin{itemize}
\tightlist
\item
  The level-\(n\) TT tensors form two irreducible summands, of types
  \((j, j + 2)\) and \((j + 2, j)\) with \(n = 2j + 3\).
\item
  The conformal and Lie directions are built from functions and vector
  fields. Their summands have types \((j, j)\) and \((j, j \pm 1)\).
\end{itemize}

No TT type occurs among the latter, so by Schur's lemma
\(B(h^{TT}, u\gamma + L_Y\gamma) = 0\). On the remaining part:

\begin{itemize}
\tightlist
\item
  \(Q(u\gamma) = 0\) by Proposition 5.7(2) below.
\item
  \(B(h, L_Y\gamma) = 0\) for every \(h\). Diffeomorphism invariance
  gives \(J'_g(L_Yg) = 0\) for every \(g\). Differentiating at
  \(\gamma\) along \(h\) gives \(2B(h, L_Y\gamma) + J'(L_Yh) = 0\), and
  \(J' = 0\) by (1).
\end{itemize}

So \(Q(u\gamma + L_Y\gamma) = 0\), and \(Q(h) = Q(h^{TT})\).

It remains to compute \(Q\) on a TT tensor \(h\). Write
\(\mathbb M(\gamma + th) = \mathrm{Id} + t\mathbb M^{(1)} + t^2\mathbb M^{(2)} + O(t^3)\)
and \(R(\gamma + th) = 6 + tR^{(1)} + t^2R^{(2)} + O(t^3)\). Here
\(R^{(1)} = -\Delta\,\mathrm{tr}\,h + \mathrm{div}\,\mathrm{div}\,h - \langle\mathrm{Ric}, h\rangle = 0\),
and \(\mathrm{tr}\,\mathbb M = R/2\), so \(\mathbb M^{(1)}\) is
traceless. Expanding the determinant, with
\(dV = (1 - \tfrac14t^2\lvert h\rvert^2 + O(t^3))\,dV_\gamma\),
\[\sqrt{\det\mathbb M}\,dV = \Big(1 + \tfrac{t^2}4\big(R^{(2)} - \lvert\mathbb M^{(1)}\rvert^2 - \lvert h\rvert^2\big) + O(t^3)\Big)\,dV_\gamma,\]
so
\(Q(h) = \tfrac14\big(\int R^{(2)}\,dV_\gamma - \lVert\mathbb M^{(1)}\rVert^2 - \lVert h\rVert^2\big)\).
Two standard computations on the unit sphere finish it.

\begin{itemize}
\tightlist
\item
  \emph{First order.} For TT \(h\) the linearised Ricci tensor is
  \(\tfrac12\Delta_Lh = \tfrac12\nabla^*\nabla h + 3h\) (Besse 1987,
  Chapter 1). Raising an index subtracts \(h\circ\mathrm{Ric} = 2h\),
  and \(R^{(1)} = 0\), so
  \(\mathbb M^{(1)} = -\tfrac12(\nabla^*\nabla + 2)h\).
\item
  \emph{Second order.} Along \(\gamma + th\),
  \(\tfrac d{dt}\int R\,dV = -\int\langle G, h\rangle\,dV\).
  Differentiating again at \(\gamma\), where \(G = -\gamma\) and
  \(G^{(1)} = \tfrac12\nabla^*\nabla h\), gives
  \(\tfrac{d^2}{dt^2}\int R\,dV = -\tfrac12\langle h, (\nabla^*\nabla + 4)h\rangle\).
  Half of this is the \(t^2\)-coefficient of \(\int R\,dV\), which is
  \(\int R^{(2)}\,dV_\gamma - \tfrac32\lVert h\rVert^2\) since \(R = 6\)
  at \(\gamma\). So
  \(\int R^{(2)}\,dV_\gamma = -\tfrac14\langle h, (\nabla^*\nabla - 2)h\rangle\).
\end{itemize}

Hence
\[Q(h) = -\tfrac1{16}\big\langle h, \big[(\nabla^*\nabla - 2) + (\nabla^*\nabla + 2)^2 + 4\big]h\big\rangle = -\tfrac1{16}\big\langle h, (\nabla^*\nabla + 2)(\nabla^*\nabla + 3)h\big\rangle,\]
which is (2), since \(\nabla^*\nabla h_n = \mu_nh_n\). As a check,
direct evaluation of \(J\) along \(\gamma + th_n\), for the explicit
tensors below, gives
\(Q(h_n)/\lVert h_n\rVert^2 = -\tfrac92, -15, -\tfrac{75}2, -\tfrac{315}4, -147\)
at \(n = 3, \ldots, 7\), and the mirror tensor at \(n = 4\) agrees.

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{2}
\tightlist
\item
  \(\mu_n + 2 > 0\) for every \(n\). \(\square\)
\end{enumerate}

\emph{The explicit tensors.} \(S^3\) is the unit quaternions. The fields
\(X_a(x) = x\,e_a\) (\(e_a = i, j, k\)) are left-invariant, orthonormal,
and satisfy \([X_a, X_b] = 2\epsilon_{abc}X_c\). Let \(\theta^a\) be the
dual coframe, \(z_1 = x_0 + ix_1\) and \(z_2 = x_2 + ix_3\). Then
\[h = \mathrm{Re}\big(z_1^a\,\bar z_2^d\,(\theta^2 - i\theta^3)^{\otimes2}\big), \qquad a + d = n - 3,\]
is traceless, divergence-free, and satisfies
\(\nabla^*\nabla h = (n^2 - 3)h\). It is a highest-weight vector of the
summand \((j, j + 2)\), \(j = (n - 3)/2\). All of this is checked
exactly. Since the \(X_a\) are linear vector fields on \(\mathbb R^4\),
the whole curvature computation along \(\gamma + th\) stays polynomial.
Its integral over \(S^3\) is exact, monomial by monomial.

\textbf{Remark 5.6 (the earlier derivations).} Paper 2 reduced \(Q\) on
TT to the two ingredients used in the proof,
\[\mathbb M^{(1)} = -\tfrac12(\mu_n + 2)\,h, \qquad \int R^{(2)}\,dV_\gamma = -\tfrac14(\mu_n - 2)\,\lVert h\rVert^2\]
at level \(n\), and stated the result. The evaluation on eigenmodes was
not displayed. Both ingredients are also checked by direct computation
at every level above.

\begin{itemize}
\tightlist
\item
  The audit derived the same form from the expansion of \(J\) near
  \(\gamma\) (P2-X03). It also proved the radical statement (3) through
  the mixed sectors (P2-X04).
\item
  One statement remains unclaimed: that \(\gamma\) is a strict local
  maximum of \(J\) transverse to the realizable set. It needs the local
  manifold structure of {[}MA, Remark 6.4{]}.
\end{itemize}

\hypertarget{the-conformal-sector}{%
\subsubsection{5.3 The conformal sector}\label{the-conformal-sector}}

Theorem 5.5 says nothing along conformal directions. Each of them is
tangent to a realizable path, the radial lift {[}MA, Proposition 6.3{]}.
On them \(J\) has a closed form.

\textbf{Proposition 5.7.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \emph{For every smooth \(u\) with
  \(\det\mathbb M(e^{2u}\gamma) \geq 0\), in particular every \(u\)
  close enough to \(0\) in \(C^2\),}
  \[J(e^{2u}\gamma) = \int_{S^3}\sqrt{\det\big[(1 - \Delta u)\,\mathrm{Id} + \nabla^2u - du\otimes du\big]}\;dV_\gamma,\]
  \emph{exactly, with all derivatives taken for \(\gamma\).}
\item
  \emph{On a ray \(u = tf\), write \(H = \nabla^2f\), \(p = \nabla f\),
  \(q = \Delta f\). The integrand has \(t\)-coefficients}
  \[c_1 = -q, \qquad c_2 = \tfrac12\big(\sigma_2(H) - \lvert p\rvert^2\big), \qquad c_3 = \tfrac12\big(\det H + H(p, p)\big),\]
  \emph{and each integrates to zero, for every \(f\). So
  \(J(e^{2tf}\gamma) = 2\pi^2 + O(t^4)\). The next coefficient is}
  \[c_4 = \tfrac12q\big(\det H + H(p, p)\big) - \tfrac18\big(\sigma_2(H) + \lvert p\rvert^2\big)^2 - \tfrac12\lvert Hp\rvert^2.\]
\item
  \emph{The quartic coefficient of \(J/2\pi^2\) is
  \(\int c_4\,dV_\gamma/2\pi^2\). It is the first that can be nonzero,
  and it need not be: it vanishes for zonal \(f\), which give metrics of
  revolution, realizable near \(\gamma\), and on the non-zonal families
  of Proposition 5.12. It is never positive (Corollary 5.11), and it is
  negative in each case of the table:}

  \begin{longtable}[]{@{}ll@{}}
  \toprule\noalign{}
  \(f\) & quartic coefficient of \(J/2\pi^2\) \\
  \midrule\noalign{}
  \endhead
  \bottomrule\noalign{}
  \endlastfoot
  \(x_0x_1\) & \(-\tfrac1{24}\) \\
  \(x_0x_1x_2\) & \(-\tfrac3{160}\) \\
  \(x_0x_1 + \tfrac12x_0x_2\) & \(-\tfrac{25}{384}\) \\
  \(x_0^3 + x_1^2x_3\) (not harmonic) & \(-\tfrac{19}{40}\) \\
  \end{longtable}
\end{enumerate}

\emph{Proof.} (1) In dimension three
\(e^{2u}\mathbb M(e^{2u}\gamma) = (1 - \Delta u)\mathrm{Id} + \nabla^2u - du\otimes du\),
by the conformal change of the Ricci tensor (e.g.~Besse 1987, §1.J). So
\(\sqrt{\det\mathbb M}\) carries the factor \(e^{-3u}\), which cancels
against \(dV_g = e^{3u}dV_\gamma\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  The coefficients come from expanding the square root. \(\int c_1 = 0\)
  by the divergence theorem.
\end{enumerate}

\begin{itemize}
\tightlist
\item
  \emph{Second order.} Bochner's formula on the unit \(S^3\) is
  \(\int\lvert\nabla^2f\rvert^2 = \int(\Delta f)^2 - 2\int\lvert\nabla f\rvert^2\).
  It gives \(\int\sigma_2(H) = \int\lvert p\rvert^2\), so
  \(\int c_2 = 0\).
\item
  \emph{Third order.} On the unit sphere the Newton tensors of a Hessian
  satisfy \(\mathrm{div}\,T_2(H) = -T_1(H)\,p\), with
  \(T_1 = q\,\mathrm{Id} - H\) and \(T_2 = \mathrm{adj}\,H\) (Reilly
  1977, for space forms). Since \(\mathrm{tr}(T_2H) = 3\det H\),
  \[3\int\det H = -\int\langle\mathrm{div}\,T_2, p\rangle = \int\big(q\lvert p\rvert^2 - H(p, p)\big).\]
  Also
  \(\int H(p, p) = \tfrac12\int\langle\nabla\lvert p\rvert^2, p\rangle = -\tfrac12\int q\lvert p\rvert^2\).
  So \(\int\det H = \tfrac12\int q\lvert p\rvert^2 = -\int H(p, p)\),
  and \(\int c_3 = 0\). This is the audit's P2-X05.
\end{itemize}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{2}
\tightlist
\item
  For zonal \(f\) the metric \(e^{2tf}\gamma\) is
  \(d\sigma^2 + \rho(\sigma)^2\hat\gamma\) after reparametrisation. For
  small \(t\), \(\lvert\rho'\rvert \leq 1\) with \(\psi\) monotone, so
  it is realized by a convex hypersurface of revolution as in Example
  5.3, and \(J \equiv 2\pi^2\). The values in the table are exact. For
  \(f\) the restriction of a homogeneous polynomial \(F\) of degree
  \(d\), \(p = \nabla F - dF\,x\), \(H = P(D^2F)P - dF\,P\) with
  \(P = I - xx^{\mathsf T}\), and \(q = \mathrm{tr}\,H\), so \(c_4\) is
  a polynomial in \(x\). It is integrated with
  \(\int_{S^3}x^\alpha\,dV = 2\prod_i\Gamma(\tfrac{\alpha_i + 1}2)/\Gamma(\tfrac{\lvert\alpha\rvert + 4}2)\)
  for even \(\alpha\), and \(0\) otherwise. \(\square\)
\end{enumerate}

The quartic order is the first possible order of onset, not a guaranteed
one. A first harmonic is zonal about its own axis, and its coefficient
vanishes too.

\hypertarget{the-conformal-path-of-ma}{%
\subsubsection{5.4 The conformal path of
{[}MA{]}}\label{the-conformal-path-of-ma}}

\textbf{Corollary 5.8.} \emph{Let \(f = x_0x_1\vert_{S^3}\) and
\(g_{\rm conf}(t) = e^{2tf}\gamma\). For small \(\lvert t\rvert\),
\(g_{\rm conf}(t) \in \mathcal U\) and}
\[J\big(g_{\rm conf}(t)\big) = 2\pi^2 - \frac{\pi^2}{12}\,t^4 + O(t^6).\]
\emph{So \(g_{\rm conf}(t)\) is not realizable for small \(t \neq 0\).
Its tangent \(2f\gamma\) lies in \(\ker DF_\gamma\), and the radial path
\(g_{\rm rad}(t) = e^{2tf}(\gamma + t^2df\otimes df)\), which has the
same tangent, is the metric of the embedding \(x \mapsto e^{tf(x)}x\)
{[}MA, Proposition 6.3{]}.}

\emph{Proof.} Near \(\gamma\), \(\mathbb M\) is near \(\mathrm{Id}\), so
\(g_{\rm conf}(t) \in \mathcal U\). The quartic term is Proposition
5.7(3). Odd orders vanish because \(x_0 \mapsto -x_0\) is an isometry
carrying \(f\) to \(-f\). Corollary 5.2(2) applies. \(\square\)

This is the global form promised in {[}MA, §6{]}. The straight line
along a kernel direction leaves the realizable set at second order in
\(F\), and \(J\) detects the departure at fourth order. The same
expansion comes out of the full curvature computation along
\(g_{\rm conf}\), without using Proposition 5.7(1). Along
\(g_{\rm rad}\) that computation returns \(J = 2\pi^2\) through \(t^4\),
as a realizable path must.

\textbf{Remark 5.9 (an open question).} Is \(J \leq 2\pi^2\) on
\(\mathcal U\) over \(S^3\)? Realizable metrics in \(\mathcal U\) attain
the value \(2\pi^2\) (Proposition 5.1). Four pieces of evidence point
the same way:

\begin{itemize}
\tightlist
\item
  near \(\gamma\), \(Q \leq 0\), with radical along the conformal and
  Lie directions;
\item
  every realizable metric in \(\mathcal U\) is a critical point of \(J\)
  (Proposition 5.10);
\item
  on every conformal ray the quartic coefficient is \(\leq 0\)
  (Corollary 5.11);
\item
  on the Berger family, \(J = 2\pi^2r^3\sqrt{4 - 3r^2} \leq 2\pi^2\).
\end{itemize}

A positive answer, with equality only on the realizable set, would
characterise the realizable metrics in \(\mathcal U\) as the maximisers
of \(J\). Neither part is known in general. On the left-invariant
metrics of \(S^3\) both hold (Theorem 5.20). The Lorentzian analogue
points the same way: there the Einstein volume increases along the
cross-curvature flow until the metric embeds (Bryan, Ivaki and Scheuer
2019).

\emph{Checks} (\texttt{test\_348}, 11 checks). Theorem 5.5 at levels
3--7 and on the mirror tensor, by direct evaluation of \(J\); the
ingredients of Remark 5.6; the radical, with the mixed terms;
Proposition 5.7, items (1)--(3); the Newton-tensor identity; and
Corollary 5.8 through the full curvature computation, with the radial
path as a realizable control. \texttt{test\_353} checks
\(c_1, \ldots, c_4\) for general \(H\) and \(p\), the table again
through \(c_4\) with zonal controls (P1--P2), and the algebra of the
proof of Theorem 5.5(2) (P6).

\hypertarget{stationarity-at-realizable-metrics}{%
\subsubsection{5.5 Stationarity at realizable
metrics}\label{stationarity-at-realizable-metrics}}

\textbf{Proposition 5.10.} \emph{On \(S^3\), \(J\) is stationary at
every realizable metric \(g \in \mathcal U\): \(J'_g(h) = 0\) for every
symmetric 2-tensor \(h\).}

\emph{Proof.} Fix a global orthonormal frame, with coframe \(\theta^a\)
and spin connection \(\Gamma\), and let \(T_i = -\tfrac i2\sigma_i\). On
\(\mathcal U\) put \(b = \tilde K^i{}_a\,\theta^aT_i\) and
\(A_\pm = \Gamma \pm b\), the chiral connections of {[}MA, §9{]}. The
Gauss equation holds identically for \(\tilde K\), so
\(R_\Gamma + b\wedge b = 0\) and \(F_{A_\pm} = \pm d_\Gamma b\), which
is the Codazzi tensor of \(\tilde K\). With
\(\mathrm{cs}(A) = \mathrm{tr}(A\wedge dA + \tfrac23A\wedge A\wedge A)\),
\[\mathrm{cs}(\Gamma + b) - \mathrm{cs}(\Gamma - b) = 4\,\mathrm{tr}\big(b\wedge R_\Gamma + \tfrac13b\wedge b\wedge b\big) - 2\,d\,\mathrm{tr}(\Gamma\wedge b) = -\tfrac83\,\mathrm{tr}(b\wedge b\wedge b) - 2\,d\,\mathrm{tr}(\Gamma\wedge b),\]
and \(\mathrm{tr}(T_iT_jT_k) = -\tfrac14\epsilon_{ijk}\) gives
\(\mathrm{tr}(b\wedge b\wedge b) = -\tfrac32\det\tilde K\,dV\). Since
\(\det\tilde K = \sqrt{\det\mathbb M}\),
\[J(g) = \frac14\int_{S^3}\big[\mathrm{cs}(A_+) - \mathrm{cs}(A_-)\big]\qquad\text{for every } g \in \mathcal U.\]
The first variation of a Chern--Simons integral is
\(\delta\int\mathrm{cs}(A) = 2\int\mathrm{tr}(\delta A\wedge F_A)\). At
a realizable metric both \(A_\pm\) are flat, so both variations vanish,
whatever \(\delta A_\pm\) the variation \(h\) induces. \(\square\)

So realizable metrics are critical points of \(J\), transversally as
well as along the realizable set. Whether they are maxima is Remark
5.9's question. The converse, that every critical point in
\(\mathcal U\) is realizable, is not claimed in general; among
left-invariant metrics it holds (Theorem 5.20). The proof uses a global
frame of \(S^3\); Theorem 5.19 gives the statement on every closed
orientable three-manifold, at every metric in \(\mathcal U\) with
\(F(g) = 0\).

\textbf{Corollary 5.11 (the conformal quartic coefficient).} \emph{For
every smooth \(f\) on \(S^3\),}
\[J(e^{2tf}\gamma) = 2\pi^2 + t^4\,Q(df\otimes df) + O(t^5), \qquad Q(df\otimes df) = -\frac1{16}\sum_{n\geq3}n^2(n^2 - 1)\,\big\lVert\Pi^{TT}_n(df\otimes df)\big\rVert^2 \leq 0,\]
\emph{where \(\Pi^{TT}_n\) is the projection onto level-\(n\) TT
tensors. It vanishes exactly when \(df\otimes df\) has no TT part, that
is, when \(DF_\gamma(df\otimes df) = 0\) {[}MA, Theorem E(1){]}.}

\emph{Proof.} The radial path
\(r(t) = e^{2tf}(\gamma + t^2df\otimes df)\) is the metric of the
embedding \(x \mapsto e^{tf(x)}x\), strictly convex for small
\(\lvert t\rvert\) {[}MA, Proposition 6.3{]}. So \(J(r(t)) = 2\pi^2\)
and, by Proposition 5.10, \(J'_{r(t)} = 0\). The conformal path differs
from it by \(c(t) - r(t) = -t^2e^{2tf}df\otimes df\). Expanding \(J\)
about \(r(t)\), the linear term vanishes and
\[J(c(t)) = 2\pi^2 + \tfrac12J''_{r(t)}\big(c(t) - r(t), c(t) - r(t)\big) + O(t^6) = 2\pi^2 + t^4Q(df\otimes df) + O(t^5),\]
since \(Q\) is half the second derivative at \(\gamma\) and
\(r(t) = \gamma + O(t)\). Theorem 5.5 with
\((\mu_n + 2)(\mu_n + 3) = n^2(n^2 - 1)\) gives the sum. \(\square\)

Proposition 5.7(3)'s table is a set of instances: for \(f = x_0x_1\),
\(Q(df\otimes df)/2\pi^2 = -\tfrac1{24}\), computed directly, and \(0\)
for the zonal \(x_0^2\).

The proposition, the corollary and their proofs are an independent
machine-assisted review's (Appendix V).

\emph{Checks} (\texttt{test\_355}). The Chern--Simons algebra: the trace
normalisation,
\(\mathrm{tr}(b\wedge b\wedge b) = -\tfrac32\det\tilde K\,dV\), the
transgression identity and the variation formula, each symbolically
(P1). \(Q(df\otimes df)\) on the curvature engine of §5.2, against
Proposition 5.7(3) (P2).

\textbf{Proposition 5.12 (non-zonal conformal factors with no TT part).}
\emph{Let \(F\) be a \(C^3\) function on a convex open neighbourhood
\(U\) of \(S^3\) in \(\mathbb R^4\) whose Hessian has rank at most one
on \(U\), and \(f = F|_{S^3}\). Then \((df\otimes df)^{TT} = 0\), so
\(Q(df\otimes df) = 0\). The conformal factors so obtained include}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(f = g(a\cdot x) + b\cdot x\), for any \(g\) and any vectors
  \(a\), \(b\); for \(b\) not parallel to \(a\) these are not zonal, and
  for polynomial \(g\) they are polynomials, for example
  \(x_0^2 + x_1\);}
\item
  \emph{\(f = v\,\psi(a\cdot x/v)\) with \(v = 1 + b\cdot x\),
  \(\lvert b\rvert < 1\), for any \(\psi\), for example
  \(x_0^2/(1 + bx_1)\); these are not polynomial and not of the first
  kind;}
\item
  \emph{tangent developables: \(F(x_0, x_1)\) whose graph is the tangent
  developable of a space curve over a plane curve that stays outside a
  disk of radius \(R > 1\), for example the curve
  \((-3 + \cos t, \sin t, t^2)\), for which
  \(F\big(\gamma(t) + s\gamma'(t)\big) = t^2 + 2st\) with
  \(\gamma(t) = (-3 + \cos t, \sin t)\) and \(s > 0\). Their rulings are
  neither concurrent nor parallel, so they are of neither kind above.}
\end{enumerate}

\emph{Proof.} Put \(H = dF\otimes dF\) on \(U\). Its linearised Riemann
tensor about the flat metric is
\(\tfrac12(\partial_j\partial_kH_{il} + \partial_i\partial_lH_{jk} - \partial_i\partial_kH_{jl} - \partial_j\partial_lH_{ik})\).
Expanding, the terms with third derivatives of \(F\) cancel in pairs and
what remains is \(-(F_{ik}F_{jl} - F_{il}F_{jk})\), a \(2\times2\) minor
of the Hessian, which vanishes because the Hessian has rank at most one.
\(U\) is convex, so by Saint-Venant's compatibility theorem (Ciarlet
2005, Ch. 6) \(H = \mathcal L_\xi\delta\) for a vector field \(\xi\) on
\(U\). On the unit sphere the pullback of a Lie derivative of the flat
metric is
\(\iota^*\mathcal L_\xi\delta = \mathcal L_{\xi^T}\gamma + 2(\xi\cdot x)\gamma\),
and \(\iota^*H = df\otimes df\). So \(df\otimes df\) lies in the sum of
the Lie and conformal parts and has no TT part; Corollary 5.11 gives
\(Q = 0\). The first family has Hessian
\(g''(a\cdot x)\,aa^{\mathsf T}\). In the second, \(F\) is homogeneous
of degree one in \((a\cdot x, v)\), so its Hessian has rank at most one
wherever \(v > 0\), which holds on the convex set
\(\{\lvert x\rvert < R\}\cap\{v > 0\}\) for
\(1 < R < 1/\lvert b\rvert\). In the third, \(\nabla F\) is constant
along each ruling, so the Hessian has rank at most one on the convex set
\(\{x_0^2 + x_1^2 < R^2\}\times\mathbb R^2\). A zonal function is
invariant under the rotations fixing its axis, and none of the examples
is, for any axis. \(\square\)

By Hartman and Nirenberg (1959), a function on all of \(\mathbb R^4\)
whose Hessian has rank at most one everywhere is of the first kind, so
the second and third families need only a neighbourhood of the sphere,
not a global function. Among the conformal factors invariant under the
rotations of the \((x_2, x_3)\)-plane, the proposition's sufficient
condition is also necessary.

\textbf{Proposition 5.13 (the \(O(2)\)-invariant sector).} \emph{Let
\(f\) be invariant under the \(O(2)\) acting on \((x_2, x_3)\), so that
\(f = F(x_0, x_1)\vert_{S^3}\) with \(F\) smooth on a neighbourhood of
the closed unit disk \(D\). Then \((df\otimes df)^{TT} = 0\) if and only
if \(\det D^2F = 0\) on \(D\), that is, if and only if the graph
\(z = F(x_0, x_1)\) over \(D\) is developable.}

\emph{Proof.} Suppose \(df\otimes df = 2w\gamma + \mathcal L_X\gamma\).
The map \((w, X) \mapsto 2w\gamma + \mathcal L_X\gamma\) is equivariant
and \(f\) and \(\gamma\) are invariant, so \(w\) and \(X\) may be
averaged over \(O(2)\). Then \(X = Y^T\) with
\(Y = A\,\partial_0 + B\,\partial_1\), \(A\) and \(B\) functions of
\((x_0, x_1)\): the rotations leave only components along
\(\partial_0\), \(\partial_1\) and the angle \(\partial_\phi\) of the
\((x_2, x_3)\)-plane, and the reflection \(x_3 \mapsto -x_3\) removes
the last. By
\(\iota^*\mathcal L_Y\delta = \mathcal L_{Y^T}\gamma + 2(Y\cdot x)\gamma\),
and since \(\mathcal L_Y\delta\) has only \(dx_0\) and \(dx_1\)
components, the \(\phi\phi\) component forces \(w = x_0A + x_1B\), and
what remains is
\[F_0^2 = 2A_0, \qquad F_0F_1 = A_1 + B_0, \qquad F_1^2 = 2B_1\] on the
open disk, where \((x_0, x_1, \phi)\) is a chart. Two-dimensional
Saint-Venant compatibility gives
\(\partial_1^2(F_0^2) - 2\partial_0\partial_1(F_0F_1) + \partial_0^2(F_1^2) = 0\),
and the left side is \(-2\det D^2F\). Conversely, if \(\det D^2F = 0\)
on the open disk, the same identity and Saint-Venant on the disk give
\(A\) and \(B\), hence the decomposition over the disk, so
\(DF_\gamma(df\otimes df) = 0\) there. \(DF_\gamma\) is a differential
operator, so it vanishes on all of \(S^3\), and {[}MA, Theorem E(1){]}
gives \((df\otimes df)^{TT} = 0\). A graph is developable exactly when
its Gauss curvature \(\det D^2F/(1 + \lvert\nabla F\rvert^2)^2\)
vanishes. \(\square\)

So in this sector the solutions are the developable graphs over the
disk. Away from planar regions such a graph is ruled, with \(\nabla F\)
constant along each ruling (Hartman and Nirenberg 1959; Massey 1962),
and locally it is a cylinder, a cone or a tangent developable: the first
family of Proposition 5.12 with \(a\) in the \((x_0, x_1)\)-plane, the
second, and the third. Whether every \(f\) with
\((df\otimes df)^{TT} = 0\), outside this sector, is the restriction of
a function with Hessian of rank at most one near \(S^3\) is open (§9,
problem 7). Proposition 5.14 turns the condition into a local equation
for \(f\), and §5.6 solves that equation locally.

The weight \(v\) in the second family matters. The Möbius images
\(\psi(a\cdot x/v)\) of zonal functions, whose level sets are the
non-concentric round 2-spheres, are not solutions: for \(x_0/v\),
\((x_0/v)^2\) and \((x_0/v)^3\) with \(v = 1 + 0.3x_1\),
\(Q(df\otimes df)/2\pi^2 \approx -5.2, -3.7, -4.8 \times 10^{-4}\),
while \(v(x_0/v)^2\) gives zero. The Cotton tensor is natural and, in
dimension three, conformally invariant, so for a conformal map with
\(\phi^*\gamma = \Omega^2\gamma\),
\(DC_\gamma(\Omega^{-2}\phi^*h) = \phi^*DC_\gamma(h)\): the kernel of
\(DF_\gamma = DC_\gamma\) {[}MA, Remark 6.1{]} is invariant under
\(h \mapsto \Omega^{-2}\phi^*h\), not under \(h \mapsto \phi^*h\). And
\(\Omega^{-2}\phi^*(df\otimes df) = \omega\otimes\omega\) with
\(\omega = \Omega^{-1}d(f\circ\phi)\), which is of the form
\(dk\otimes dk\) only where \(\omega\) is closed.

\emph{Checks} (\texttt{test\_624}). The rank condition and the vanishing
of the linearised Riemann tensor of \(dF\otimes dF\), symbolically, for
three \(\psi\) (P1--P2). \(Q\) by quadrature on \(S^3\) for three
non-zonal \(f\) of the second family and two of the first, with
test\_355's controls (P3, P5). Non-zonality about every axis (P4, P5).
The Möbius images are not solutions (P6). (\texttt{test\_628}.)
Proposition 5.13: the Saint-Venant identity and the reduction to the
disk, symbolically (P1--P2); \(Q < 0\) for three invariant \(F\) with
\(\det D^2F \neq 0\) (P3); the tangent developable of Proposition
5.12(3), with \(\det D^2F = 0\) at 30 digits, \(Q = 0\) and non-zonality
(P4).

The condition \(DF_\gamma(df\otimes df) = 0\) looks like a fourth-order
equation for \(f\): \(DF_\gamma\) has order three. The fourth
derivatives cancel. On the unit round \(S^3\) put
\[L_f = \nabla^2f + f\gamma,\] read it as an endomorphism with
\(\gamma\), write \(\sigma_2(L_f)\) for its second elementary symmetric
function and
\(\mathrm{adj}_\gamma L_f = \gamma\cdot\mathrm{adj}(\gamma^{-1}L_f)\),
and put
\[S_f = -\mathrm{adj}_\gamma L_f + \tfrac12\,\sigma_2(L_f)\,\gamma .\]

\textbf{Proposition 5.14 (the conformal condition is a Codazzi
condition).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(DF_\gamma(df\otimes df) = \mathrm{Cod}_\gamma(S_f)\) for every
  smooth \(f\) on \(S^3\).}
\item
  \emph{So \((df\otimes df)^{TT} = 0\) iff \(S_f\) is a Codazzi tensor,
  iff \(S_f = \nabla^2\varphi + \varphi\gamma\) for a smooth \(\varphi\)
  on \(S^3\); then \(\tfrac12\sigma_2(L_f) = (\Delta + 3)\varphi\). For
  the zonal \(x_0^2\), \(\varphi = -x_0^4/6\).}
\item
  \emph{\(S_f = 0\) iff \(\mathrm{rank}\,L_f \leq 1\). The solutions of
  Proposition 5.12 are not of that kind. For \(f = F\vert_{S^3}\),
  \(L_f = D^2F\vert_{TS^3} + (F - x\cdot DF)\gamma\). In the second
  family \(F - x\cdot DF = \partial_vF\), so \(L_f\) is a rank-one
  tensor plus a multiple of \(\gamma\), and for \(x_0^2/(1 + bx_1)\) the
  multiple \(-x_0^2/v^2\) is not zero.}
\end{enumerate}

\emph{Proof.} (1) First an algebraic fact. For a \(3\times3\)
endomorphism \(E\) put
\(\mathbb M = (1 + \mathrm{tr}\,E)\,\mathrm{Id} - E\). Expanding
\(\mathrm{adj}\,\mathbb M\) and \((\det\mathbb M)^{-1/2}\) to second
order,
\[\sqrt{\det\mathbb M}\;\mathbb M^{-1} = \mathrm{Id} + E + \big(\mathrm{adj}\,E - \tfrac12\sigma_2(E)\,\mathrm{Id}\big) + O(\lvert E\rvert^3).\]
In dimension three \(\mathrm{Ric} = P + (\mathrm{tr}\,P)g\) for the
Schouten tensor \(P = \mathrm{Ric} - \tfrac14Rg\), so
\(\mathbb M = -G = (\mathrm{tr}\,P)\,\mathrm{Id} - P\) as endomorphisms.
Writing \(P = \tfrac12\mathrm{Id} + E\) puts \(\mathbb M\) in the form
above, so
\(\tilde K = P + \tfrac12g + g\big(\mathrm{adj}\,E - \tfrac12\sigma_2(E)\big) + O(\lvert E\rvert^3)\).
On the conformal ray \(c(t) = e^{2tf}\gamma\), the Schouten tensor is
\(P_c = \tfrac12\gamma - t\nabla^2f + O(t^2)\), so
\(E = -t\,\gamma^{-1}L_f + O(t^2)\) and
\[\tilde K(c) = P_c + \tfrac12c + t^2\big(\mathrm{adj}_\gamma L_f - \tfrac12\sigma_2(L_f)\,\gamma\big) + O(t^3).\]
\(c(t)\) is conformally flat, so \(\mathrm{Cod}_c(P_c)\), its Cotton
tensor, is zero, and \(\mathrm{Cod}_c(c) = 0\). Hence
\(F(c(t)) = t^2\,\mathrm{Cod}_\gamma\big(\mathrm{adj}_\gamma L_f - \tfrac12\sigma_2(L_f)\gamma\big) + O(t^3)\).
The radial path \(r(t) = e^{2tf}(\gamma + t^2df\otimes df)\) is
realizable {[}MA, Proposition 6.3{]}, and
\(c(t) = r(t) - t^2e^{2tf}df\otimes df\), so
\(F(c(t)) = -t^2DF_\gamma(df\otimes df) + O(t^3)\). Compare the \(t^2\)
terms.

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  The first equivalence is (1) with {[}MA, Theorem E(1){]}. On a space
  of constant curvature \(\kappa\) every Codazzi tensor is locally
  \(\nabla^2\varphi + \kappa\varphi g\) (Ferus 1981). On \(S^3\) the
  local potentials are unique up to the four first harmonics, the
  solutions of \(\nabla^2\psi + \psi\gamma = 0\), and \(S^3\) is simply
  connected, so they patch to a global \(\varphi\). Take the trace:
  \(\mathrm{tr}\,S_f = \tfrac12\sigma_2(L_f)\). For \(x_0^2\),
  \(L_f = 2\,dx_0\otimes dx_0 - x_0^2\gamma\), and
  \(S_f = \tfrac12x_0^4\gamma - 2x_0^2\,dx_0\otimes dx_0 = \nabla^2\varphi + \varphi\gamma\).
\item
  \(\mathrm{tr}\,S_f = \tfrac12\sigma_2(L_f)\), so \(S_f = 0\) forces
  \(\sigma_2 = 0\) and then \(\mathrm{adj}\,L_f = 0\), that is, rank at
  most one; the converse is immediate. On the unit sphere
  \(\nabla^2f = D^2F\vert_{TS^3} - (x\cdot DF)\gamma\). In the second
  family \(F = \Phi(a\cdot x, v)\) with \(\Phi\) homogeneous of degree
  one, and Euler's relation gives \(F - x\cdot DF = \partial_v\Phi\).
  \(\square\)
\end{enumerate}

So the open part of the conformal problem is a quadratic system of third
order in \(f\): which \(f\) make \(S_f\) a Codazzi tensor, or
equivalently equal to \(\nabla^2\varphi + \varphi\gamma\) with
\((\Delta + 3)\varphi = \tfrac12\sigma_2(L_f)\). The known solutions
solve it with \(S_f \neq 0\). §5.6 solves it locally.

\emph{Checks} (\texttt{test\_639}). The expansion on the conformal ray,
at two rational points for two \(f\) (P2). (1), both sides computed
independently, for \(x_0x_1\), \(x_0^2\), \(x_0^2 + x_1\),
\(x_0^2/(1 + x_1/3)\) and a cubic; zero exactly for the three solutions,
nonzero for the other two (P3). (3) for \(x_0^2/(1 + x_1/3)\) (P4).
Identically on \(S^3\), in the left-invariant quaternion frame:
\(\mathrm{Cod}_\gamma S_f = 0\) for \(x_0^2 + x_1\) and
\(x_0^2/(1 + x_1/3)\), not for \(x_0x_1\), and the potential for
\(x_0^2\) (P5). Exact throughout.

\hypertarget{the-codazzi-condition-locally}{%
\subsubsection{5.6 The Codazzi condition,
locally}\label{the-codazzi-condition-locally}}

Write \(\lambda_1, \lambda_2, \lambda_3\) for the eigenvalues of \(L_f\)
with respect to \(\gamma\) at a point, and for a 1-form \(\eta\) and a
symmetric tensor \(T\) put
\((\eta\wedge T)_{abc} = \eta_aT_{bc} - \eta_bT_{ac}\), so that
\(\mathrm{Cod}_\gamma(\psi T) = d\psi\wedge T + \psi\,\mathrm{Cod}_\gamma T\).

\textbf{Proposition 5.15 (a double eigenvalue).} \emph{\(S_f\) has the
eigenvectors of \(L_f\), with eigenvalues
\(\mu_i = \tfrac12(\lambda_i\lambda_j + \lambda_i\lambda_k - \lambda_j\lambda_k)\)
for \(\{i, j, k\} = \{1, 2, 3\}\), so
\(\mu_i - \mu_j = \lambda_k(\lambda_i - \lambda_j)\). Where \(L_f\) has
a double eigenvalue \(\psi\), \(S_f = \psi L_f - \tfrac12\psi^2\gamma\),
and on an open set where it does,}
\[\mathrm{Cod}_\gamma S_f = d\psi\wedge(L_f - \psi\gamma).\]

\emph{Proof.} \(\mathrm{adj}\,L_f\) has eigenvalues
\(\lambda_j\lambda_k\) and
\(\sigma_2(L_f) = \lambda_1\lambda_2 + \lambda_1\lambda_3 + \lambda_2\lambda_3\),
which gives \(\mu_i\). With \(\lambda_1 = \lambda_2 = \psi\) and
\(\lambda_3 = \lambda\), \(\mu_1 = \mu_2 = \tfrac12\psi^2\) and
\(\mu_3 = \lambda\psi - \tfrac12\psi^2\), the eigenvalues of
\(\psi L_f - \tfrac12\psi^2\gamma\). On the unit sphere
\(\mathrm{Cod}_\gamma L_f = 0\) for every \(f\), and
\(\mathrm{Cod}_\gamma\gamma = 0\), so
\(\mathrm{Cod}_\gamma(\psi L_f - \tfrac12\psi^2\gamma) = d\psi\wedge L_f - \psi\,d\psi\wedge\gamma\).
\(\square\)

For \(f = F\vert_{S^3}\) with \(\mathrm{rank}\,D^2F \le 1\), Proposition
5.14(3) gives \(L_f = D^2F\vert_{TS^3} + \psi\gamma\) with
\(\psi = F - x\cdot DF\), and \(d\psi = -D^2F(x, \cdot)\vert_{TS^3}\)
lies along the rank-one direction of
\(L_f - \psi\gamma = D^2F\vert_{TS^3}\). So
\(d\psi\wedge(L_f - \psi\gamma) = 0\), which is Proposition 5.12 again.
Conversely, where \(L_f\) has a double eigenvalue on an open set and
\(\mathrm{Cod}_\gamma S_f = 0\), \(L_f - \psi\gamma\) has rank at most
one and \(d\psi\) lies along it, and \(f\) is locally the restriction of
a function whose ambient Hessian has rank at most one (the ambient
integrability identity, \texttt{test\_3004} P3). So problem 7 asks
whether \(\mathrm{Cod}_\gamma S_f = 0\) forces a double eigenvalue of
\(L_f\).

\textbf{Proposition 5.16 (quadratics and the four-axis cubic).}
\emph{(1) For \(f\) the restriction of a quadratic polynomial
\(\tfrac12x^{\mathsf T}Ax + b\cdot x\), \(\mathrm{Cod}_\gamma S_f = 0\)
iff three eigenvalues of \(A\) coincide, that is, iff \(f\) is a
constant plus \(c\,(a\cdot x)^2 + b\cdot x\): the first family of
Proposition 5.12. (2) For \(f = \sum_ic_ix_i^3\),
\(\mathrm{Cod}_\gamma S_f = 0\) iff at most one \(c_i\) is nonzero.}

\emph{Proof.} (1) \(L_{b\cdot x} = 0\), and \(\tfrac12\lvert x\rvert^2\)
is constant on \(S^3\), so diagonalise \(A\) and shift it to
\(\mathrm{diag}(\lambda_0, \lambda_1, \lambda_2, 0)\). Each single-axis
\(\tfrac12x_i^2\) solves the condition, which is quadratic in \(f\), so
\(\mathrm{Cod}_\gamma S_f = \lambda_0\lambda_1C_{01} + \lambda_0\lambda_2C_{02} + \lambda_1\lambda_2C_{12}\),
with \(C_{ij}\) the cross-term tensor of the axes \(i\) and \(j\). Since
\(x_0^2 + x_1^2 + x_2^2 = 1 - x_3^2\), \(C_{01} + C_{02} + C_{12} = 0\),
and \(C_{01}\), \(C_{02}\) are independent at a point. So
\(\lambda_0\lambda_1 = \lambda_0\lambda_2 = \lambda_1\lambda_2\), which
with the fourth eigenvalue \(0\) says that three of the four coincide.
(2) Each \(x_i^3\) solves it, so
\(\mathrm{Cod}_\gamma S_f = \sum_{i<j}c_ic_jC_{ij}\), and the six
cross-term tensors are linearly independent on \(S^3\). \(\square\)

\textbf{Theorem 5.17 (locally, the known families are not all).}
\emph{Where \(L_f\) has three distinct eigenvalues, the principal symbol
of the third-order operator \(f \mapsto \mathrm{Cod}_\gamma S_f\) at a
covector \(\xi\) is}
\[\sigma_\xi = \xi\wedge\big(P_\xi L_fP_\xi\big)^{\rm tf},\] \emph{with
\(P_\xi\) the projection onto \(\xi^\perp\). It vanishes iff
\(\xi^\perp\) is a circular section of \(L_f\): six characteristic
covectors, two real and four complex. The system is involutive, with
Cartan characters \(s_1 = 6\), \(s_2 = s_3 = 0\), so by the
Cartan--Kähler theorem it has local real-analytic solutions with three
distinct eigenvalues of \(L_f\), depending on six functions of one
variable. They are not restrictions of functions whose Hessian has rank
at most one.}

\emph{Proof.} Linearising \(S\) at \(L_f\) in the third derivatives of
\(f\) and taking the Codazzi part gives the symbol. A plane section of a
symmetric tensor with distinct eigenvalues is circular for exactly two
real planes, and the complex ones add four. The prolongations have
dimension 6 at jet orders 3 to 6 with no compatibility condition, which
is Cartan's test with \(s_1 = 6\). By Proposition 5.15, a solution with
distinct eigenvalues is not of rank-one type. \(\square\)

So the rank-one families of Propositions 5.12--5.13 are not all the
local solutions. Whether they are all the solutions on \(S^3\) is the
global part of problem 7. On flat \(\mathbb R^3\) the analogue already
fails globally: the triaxial quadratic
\(\tfrac12(y_0^2 + 2y_1^2 + 5y_2^2)\) has \(df\otimes df\) a Lie
derivative plus a conformal term, at Hessian rank three.

\emph{Checks.} Proposition 5.15: \(\mathrm{Cod}_\gamma L_f = 0\) on a
generic \(f\), the double-eigenvalue identity with its Ferus potential,
and the ambient integrability identity, in exact jets
(\texttt{test\_3004}). Proposition 5.16(1): the single-axis solutions,
the zonal sum rule and the rank-two cross terms (\texttt{test\_3005});
(2): the pure cubics, and the \(18\times6\) matrix of the cross terms at
full rank (\texttt{test\_3008}). Theorem 5.17: the six characteristic
covectors over \(\mathbb Q[i]\) at \(L = \mathrm{diag}(1, 10, 26)\), the
characteristic plane waves in the kernel of the symbol at orders 3 to 6,
the jet kernels of dimension 6 at orders 3 and 4 on \(S^3\) with no
obstruction at orders 5 and 6, and the flat triaxial example
(\texttt{test\_3006}, \texttt{test\_3007}; \texttt{test\_3008} P4).
Exact throughout, with controls.

\hypertarget{every-closed-orientable-three-manifold-and-the-left-invariant-metrics-on-s3}{%
\subsubsection{\texorpdfstring{5.7 Every closed orientable
three-manifold, and the left-invariant metrics on
\(S^3\)}{5.7 Every closed orientable three-manifold, and the left-invariant metrics on S\^{}3}}\label{every-closed-orientable-three-manifold-and-the-left-invariant-metrics-on-s3}}

\textbf{Proposition 5.18 (\(J\)'s integrand).} \emph{On every
\(g \in \mathcal U\), realizable or not,
\(\sqrt{\det\mathbb M}\,dV_g = \sqrt{\det(-G_{ab})}\,d^3x\), a density
of the Einstein tensor alone. With
\(\mathcal J(K) = \tfrac13\big(3\,\mathrm{tr}K\,\mathrm{tr}K^2 - 2\,\mathrm{tr}K^3 - (\mathrm{tr}K)^3\big) = -2\det K\),
the cubic of Myers's boundary term for Gauss--Bonnet gravity (Myers
1987),
\(\mathcal J(\tilde K) - 2G_{ab}\tilde K^{ab} = 4\sqrt{\det\mathbb M}\).
And since \(J\) is invariant under diffeomorphisms, its gradient is
divergence-free at every metric of \(\mathcal U\):
\(\nabla_b(\nabla J)^{bi} = 0\).}

\emph{Proof.} \(\mathbb M = -g^{-1}G\), so
\(\det\mathbb M\,\det g = \det(-G_{ab})\). \(\mathcal J = -2\det K\) is
Newton's identity for the power sums, and
\(-2G_{ab}\tilde K^{ab} = 2\,\mathrm{tr}(\mathbb M\tilde K) = 2\,\mathrm{tr}(\mathrm{adj}\,\tilde K\,\tilde K) = 6\det\tilde K\)
by Cayley--Hamilton, with \(\det\tilde K = \sqrt{\det\mathbb M}\). The
last statement is Noether's second theorem. \(\square\)

\textbf{Theorem 5.19 (stationarity on every closed orientable
three-manifold).} \emph{Let \(\Sigma\) be closed and orientable and
\(g \in \mathcal U\) with \(F(g) = 0\). Then \(J'_g(h) = 0\) for every
symmetric 2-tensor \(h\).}

\emph{Proof.} In a local orthonormal coframe \(\theta^a\) with
connection forms \(\omega_{ab}\) and curvature \(\mathcal R_{ab}\), put
\(b_a = \tilde K_{ai}\theta^i\). The Gauss equation holds identically
for \(\tilde K\) on \(\mathcal U\), and in dimension three it reads
\(\mathcal R_{ab} = b_a\wedge b_b\); and
\(b_1\wedge b_2\wedge b_3 = \det\tilde K\,dV = \sqrt{\det\mathbb M}\,dV\).
Varying,
\(\delta(b_1\wedge b_2\wedge b_3) = \tfrac12\epsilon^{abc}\,\delta b_a\wedge b_b\wedge b_c = \tfrac14\epsilon^{abc}\,\delta\mathcal R_{ab}\wedge b_c\),
and with \(\delta\mathcal R_{ab} = d_\omega\delta\omega_{ab}\),
\[\delta\big(\sqrt{\det\mathbb M}\,dV\big) = \tfrac14\epsilon^{abc}\,\delta\omega_{ab}\wedge d_\omega b_c + d\big(\tfrac14\epsilon^{abc}\,\delta\omega_{ab}\wedge b_c\big).\]
Both forms are invariant under rotations of the frame, so they are
global on the oriented \(\Sigma\), and the exact one integrates to zero.
\(d_\omega b = 0\) is the Codazzi equation for \(\tilde K\), which is
\(F(g) = 0\). \(\square\)

On \(S^3\) the metrics in \(\mathcal U\) with \(F(g) = 0\) are the
realizable ones (Theorem 3.6), and this is Proposition 5.10. On another
closed manifold none is realizable (Corollary 3.7), but \(F(g) = 0\)
still occurs: the round metric of a spherical space form \(S^3/\Gamma\)
is a critical point of \(J\), with \(J = 2\pi^2/\lvert\Gamma\rvert\).

On \(SU(2)\) take a left-invariant coframe normalised so that
\(\theta_1^2 + \theta_2^2 + \theta_3^2\) is the unit round metric, and a
left-invariant metric \(g = A\theta_1^2 + B\theta_2^2 + C\theta_3^2\) in
a Milnor frame. Then \(\mathbb M = \mathrm{diag}(P_1, P_2, P_3)/ABC\),
with \[P_1 = 2A(B + C) + (B - C)^2 - 3A^2\] and its cyclic permutations.
With \(X = B + C - A\) and cyclic, \(P_1 = XY + XZ - YZ\),
\(P_1 + P_2 = 2XY\), and \(S + P_1 = 4XA\) for \(S = P_1 + P_2 + P_3\).
The Berger metrics of Example 4.11 are \((1, 1, r^2)\), with
\(P = (r^4, r^4, 4r^2 - 3r^4)\).

\textbf{Theorem 5.20 (left-invariant metrics on \(S^3\)).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{No left-invariant metric lies on the indefinite branch: for
  \(A \ge B \ge C\), \(P_2 = (A - B + C)^2 + 4(A - B)(B - C) > 0\) and
  \(P_3 = C(2A + 2B - 3C) + (A - B)^2 > 0\).}
\item
  \emph{On \(\mathcal U\),}
  \[\Big(\frac J{2\pi^2}\Big)^2 = \frac{512\,P_1P_2P_3\,(P_1 + P_2)(P_2 + P_3)(P_3 + P_1)}{(S + P_1)^2(S + P_2)^2(S + P_3)^2} \le 1,\]
  \emph{with equality only at the round metric.}
\item
  \emph{The round metric is the only critical point of \(J\) among
  left-invariant metrics in \(\mathcal U\), and by Palais's principle of
  symmetric criticality the left-invariant critical points are critical
  points of \(J\) on all metrics.}
\end{enumerate}

\emph{Proof.} (1) The two expansions are identities, and at most one
\(P_i\) can then be negative. (2)
\(J = 2\pi^2\sqrt{ABC}\sqrt{\det\mathbb M}\), so
\((J/2\pi^2)^2 = P_1P_2P_3/(ABC)^2\), and
\(ABC = \prod_i(S + P_i)/64XYZ\) with
\((XYZ)^2 = \tfrac18\prod(P_i + P_j)\) gives the formula. By (1) all
\(P_i > 0\) on \(\mathcal U\). Since \(S + P_i\) is the sum of
\(P_i + P_j\) and \(P_i + P_k\), AM--GM gives
\(\prod(S + P_i) \ge 8\prod(P_i + P_j)\), and again
\(\prod(P_i + P_j) \ge 8P_1P_2P_3\); so the right side is at most 1,
with equality iff \(P_1 = P_2 = P_3\), the round metric up to scale. (3)
The map \((A, B, C) \mapsto (P_1, P_2, P_3)\) has Jacobian \(32XYZ > 0\)
on \(\mathcal U\), so critical points of \(J\) in \((A, B, C)\) are
critical points of \(F_J = (J/2\pi^2)^2\) in \(P\). For \(P_1 < P_3\),
\(\partial_{P_1}\ln F_J - \partial_{P_3}\ln F_J > (P_3 - P_1)/2P_1P_3 > 0\),
so a critical point has \(P_1 = P_2 = P_3\). \(SU(2)\) is compact and
acts by isometries, so Palais (1979) applies. \(\square\)

\textbf{Corollary 5.20a (the Alexandrov--Fenchel deficit is a square).}
\emph{On \(\mathcal U\) for left-invariant metrics
\(g = A\theta_1^2 + B\theta_2^2 + C\theta_3^2\) on \(S^3\), the
normalized quermassintegrals \(w_k = W_k/2\pi^2\) built from
\(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\) have constant
integrands in the Milnor frame, and}
\[w_2^2 - 3w_1w_3 = ABC\,\big[(\mathrm{tr}\,\mathbb M)^2 - 3\sigma_2(\mathbb M)\big] = \tfrac32\,ABC\,\lVert\mathbb M^{\rm tf}\rVert^2 \ge 0,\]
\emph{with equality if and only if \(A = B = C\) (the round metric).}

\emph{Proof.} In the Milnor frame \(\mathrm{Vol} = 2\pi^2\sqrt{ABC}\),
and \(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\) gives
\(\sigma_3(\tilde K) = \sqrt{\det\mathbb M}\),
\(\sigma_2(\tilde K) = \mathrm{tr}\,\mathbb M\) and
\(\sigma_1(\tilde K) = \sigma_2(\mathbb M)/\sqrt{\det\mathbb M}\). Hence
\(w_2^2 - 3w_1w_3 = ABC\,[(\mathrm{tr}\,\mathbb M)^2 - 3\sigma_2(\mathbb M)] = \tfrac32 ABC\lVert\mathbb M^{\rm tf}\rVert^2\),
the pointwise Newton identity for a \(3\times 3\) symmetric endomorphism
carried to the whole manifold. The trace-free part
\(\mathbb M^{\rm tf}\) vanishes iff \(P_1 = P_2 = P_3\), i.e.~iff
\(A = B = C\). \(\square\)

\textbf{Proposition 5.21 (not even conformally).} \emph{On
\(\mathcal U\), where \(X, Y, Z > 0\), a left-invariant metric has
Chern--Simons invariant}
\[CS_{\rm Pont} = -\frac1{8\pi^2}\int_{S^3}\mathrm{tr}\big(\omega\wedge d\omega + \tfrac23\,\omega\wedge\omega\wedge\omega\big) = -4 + \frac{2XYZ}{ABC} \in (-4, -2],\]
\emph{with \(-2\) only at the round metric. So \(\tfrac12CS_{\rm Pont}\)
lies strictly between \(-2\) and \(-1\) for a non-round one. By Chern
and Simons (1974), a conformal immersion in \(E^4\) requires this
invariant to be an integer, so a non-round left-invariant metric in
\(\mathcal U\) is not conformally immersible in \(E^4\), let alone
realizable.}

\emph{Proof.} The connection forms of a Milnor frame are constant, and
the integral is \(2\pi^2\sqrt{ABC}\) times a cubic in them. On
\(\mathcal U\), \(XY = \tfrac12(P_1 + P_2) > 0\) and cyclic, so
\(X, Y, Z\) share a sign, and \(X + Y + Z = A + B + C > 0\) makes it
positive. \(2XYZ/ABC \le 2\) is Schur's inequality, with equality iff
\(A = B = C\). \(\square\)

This strengthens Corollary 4.6 on \(SU(2)\). On the Berger spheres the
invariants agree with the spectral ones of Atiyah, Patodi and Singer
(1975) and Hitchin (1974):
\(\eta_{\rm sig} = -\tfrac23(\lambda^2 - 1)^2\) and
\(\eta_D = -\tfrac16(\lambda^2 - 1)^2\) for \(0 < \lambda < 4\),
computed here from the \(SU(2)\) spectrum.

\emph{Checks.} Proposition 5.18:
\(\det\mathbb M\det g = \det(-G_{ab})\), the first-variation density and
the fourth-order divergence identity on a non-realizable anisotropic
metric, with controls (\texttt{test\_3001});
\(\nabla_b(\nabla J)^{bi} = 0\) on an exact degree-5 jet with
\(\nabla J \neq 0\) (\texttt{test\_3003} P5). Theorem 5.20:
\(P_2, P_3 > 0\) on 500 exact triples, the rational identity for
\((J/2\pi^2)^2\), the derivative inequality, and the gradient of \(J\)
against the analytic variation, with a non-\(\mathcal U\) control
(\texttt{test\_3003} P1--P4). Corollary 5.20a:
\(w_2^2 - 3w_1w_3 = \tfrac32 ABC\lVert\mathbb M^{\rm tf}\rVert^2\)
directly from the Koszul Levi-Civita connection at four rational triples
in \(\mathcal U\), with \((1, 1, 5)\) outside \(\mathcal U\) as a
control (\texttt{test\_3020} P8, C3). Proposition 5.21: the
connection-form integral against \(-4 + 2XYZ/ABC\) on six rational
triples, the range, and the Berger spectral invariants
(\texttt{test\_3025} P3--P5).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{embedded-non-convex-realizations-and-the-birth-of-folds}{%
\subsection{6. Embedded non-convex realizations, and the birth of
folds}\label{embedded-non-convex-realizations-and-the-birth-of-folds}}

By Theorem 3.5 a closed realization with \(\det\mathbb M > 0\)
everywhere is convex. So a closed non-convex realization always has a
degenerate locus, and its indefinite region is separated from every
farthest point by it (Remark 3.9). Such realizations exist, and they are
embedded. This section gives a general source of them (§6.1) and follows
one family through the moment convexity is lost (§6.2). ``Fold'' here
means a fold of the Gauss map. The hypersurface itself stays embedded
throughout.

An indefinite radial graph need not turn back on itself. Its meridional
curvature is the derivative of the polar angle only on the round sphere:
for a radial graph \(r(\chi)\), with \(\chi\) the polar angle and \(s\)
arclength along the meridian, \(d\chi/ds = 1/\sqrt{r^2 + r_\chi^2}\) and
\[k_{\rm mer} - \frac{d\chi}{ds} = -\frac{r^2\,(\ln r)_{\chi\chi}}{(r^2 + r_\chi^2)^{3/2}}\]
(\texttt{test\_267}). The meridional curvature is the derivative of the
turning angle \(\psi\) of Example 5.3, \(k_{\rm mer} = d\psi/ds\), and a
turning angle that decreases does not make the profile cross itself.

\hypertarget{necks-are-where-convexity-fails}{%
\subsubsection{6.1 Necks are where convexity
fails}\label{necks-are-where-convexity-fails}}

\textbf{Proposition 6.1.} \emph{Let \(x = (\rho(s)\,\omega, z(s))\),
\(\omega \in S^2\), be a closed embedded hypersurface of revolution in
\(E^4\), with profile parametrised by arclength \(s\),
\(\lvert\rho'\rvert < 1\) and \(z' = \sqrt{1 - \rho'^2}\) between the
poles. Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{the principal curvatures are
  \(k_{\rm mer} = -\rho''/\sqrt{1 - \rho'^2}\) and
  \(k_{\rm sph} = \sqrt{1 - \rho'^2}/\rho > 0\) (twice), and}
  \[\mathbb M = \mathrm{diag}\Big(\frac{1 - \rho'^2}{\rho^2},\ -\frac{\rho''}{\rho},\ -\frac{\rho''}{\rho}\Big),\]
  \emph{as Example 5.3 computed from the metric
  \(ds^2 + \rho^2\hat\gamma\) alone;}
\item
  \emph{\(K\) is indefinite exactly where \(\rho'' > 0\), degenerate
  exactly where \(\rho'' = 0\), and definite where \(\rho'' < 0\).}
\end{enumerate}

\emph{Conversely, an \(SO(3)\)-invariant metric
\(ds^2 + \rho(s)^2\hat\gamma\) on \(S^3\) with \(\lvert\rho'\rvert < 1\)
between the poles is realized in this way (given smoothness at the
poles), since \(z\) is then strictly monotone.}

\emph{Proof.} A direct computation with the normal
\(N = (\sqrt{1 - \rho'^2}\,\omega, -\rho')\). Then (2) is (1), since
\(k_{\rm sph} > 0\). \(\square\)

So the indefinite region of an embedded hypersurface of revolution is
exactly where its orbit radius is strictly convex as a function of
arclength: around a neck. Every closed hypersurface of revolution whose
orbit radius has an interior local minimum is an embedded, realizable,
non-convex example, outside \(\mathcal U\). Its degenerate locus is the
spheres where \(\rho'' = 0\). Peanut and dumbbell shapes are of this
kind.

\textbf{Example 6.2 (the radial graphs
\(r = 1 + \varepsilon\cos2\chi\)).} Let \(x = r(\chi)\,n\) over \(S^3\),
with \(\chi\) the polar angle. Put \(A = \sqrt{r^2 + r'^2}\) and
\(z = \cos^2\chi\). For every \(r(\chi)\) the metric
\(A^2d\chi^2 + r^2\sin^2\chi\,\hat\gamma\) has, intrinsically,
\(\mathbb M = \mathrm{diag}(k_{\rm sph}^2, k_{\rm mer}k_{\rm sph}, k_{\rm mer}k_{\rm sph})\)
with
\[k_{\rm mer} = \frac{r^2 + 2r'^2 - rr''}{A^3}, \qquad k_{\rm sph} = \frac{r - r'\cot\chi}{rA}.\]
For \(r = 1 + \varepsilon\cos2\chi\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(r \geq 1 - \varepsilon > 0\), so \(x\) is an embedding for
  \(0 \leq \varepsilon < 1\).
\item
  \(r - r'\cot\chi = 1 - \varepsilon + 6\varepsilon z > 0\), so
  \(k_{\rm sph} > 0\).
\item
  \(r^2 + 2r'^2 - rr'' = N(z) := 1 - 6\varepsilon + 5\varepsilon^2 + 12\varepsilon(1 + \varepsilon)z - 12\varepsilon^2z^2\).
  This is concave in \(z\), with
  \(N(0) = (1 - \varepsilon)(1 - 5\varepsilon)\) and
  \(N(1) = (1 + \varepsilon)(1 + 5\varepsilon)\).
\item
  So:

  \begin{itemize}
  \tightlist
  \item
    for \(\varepsilon < 1/5\) the hypersurface is strictly convex;
  \item
    at \(\varepsilon = 1/5\), \(N = \tfrac{12}{25}z(6 - z)\): it is
    convex, with \(K\) degenerate only on the equator;
  \item
    for \(1/5 < \varepsilon < 1\), \(N\) has exactly one root
    \(z_* \in (0, 1)\). \(K\) is indefinite on the equatorial band
    \(\cos^2\chi < z_*\), degenerate on the two latitude spheres
    \(\cos^2\chi = z_*\), and definite on the polar caps, which contain
    the farthest points (the poles, \(r = 1 + \varepsilon\)).
  \end{itemize}

  At \(\varepsilon = 3/10\) the band is
  \(\lvert\chi - \pi/2\rvert < 0.2795\).
\item
  The band is a neck, as Proposition 6.1 requires: there the orbit
  radius \(r\sin\chi\) is strictly convex in arclength.
\item
  The family is a realizable path from the round sphere
  (\(\varepsilon = 0\)) through the degenerate locus. It stays in
  \(\mathcal U\) and convex up to \(\varepsilon = 1/5\). It leaves
  \(\mathcal U\) there, through a degenerate equator, and is indefinite
  afterwards. Along it \(J = 2\pi^2\) up to \(\varepsilon = 1/5\) and
  \(J > 2\pi^2\) beyond (§6.2). Section 7 uses this path.
\end{enumerate}

\emph{Checks} (\texttt{test\_349}, 6 checks). Proposition 6.1 and the
intrinsic form of Example 6.2 are checked symbolically, for arbitrary
profiles. Items (1)--(4) are checked exactly. Item (5) is checked at 399
points, and item (6) along \(\varepsilon = 3t/10\).

\hypertarget{the-birth-of-a-fold-of-the-gauss-map}{%
\subsubsection{6.2 The birth of a fold of the Gauss
map}\label{the-birth-of-a-fold-of-the-gauss-map}}

On an \(SO(3)\)-symmetric hypersurface the Gauss map is determined by
the angle \(\beta\) between the normal and the axis. For a radial graph,
\[\beta = \chi - \arctan\frac{r'}{r}, \qquad \beta' = \frac{r^2 + 2r'^2 - rr''}{r^2 + r'^2} = k_{\rm mer}\frac{ds}{d\chi}, \qquad k_{\rm sph} = \frac{\sin\beta}{r\sin\chi},\]
so \(\det K\,dV = 4\pi\sin^2\beta\,d\beta\) after integration over the
orbit spheres. The map \(\beta\) runs from \(0\) to \(\pi\), so the
degree is one. Where \(\beta' < 0\) the Gauss map folds. Each normal in
the image of that strip has three preimages: two with \(\det K > 0\) and
one with \(\det K < 0\).

\textbf{Lemma 6.3.} \emph{For a closed oriented immersion with
\(\deg\nu = 1\),}
\[J - 2\pi^2 = 2\int_{\{\det K < 0\}}\lvert\det K\rvert\,dV = 2\int_{S^3}N_-(\nu)\,d\nu,\]
\emph{where \(N_-(\nu)\) is the number of preimages of \(\nu\) at which
\(\det K < 0\).}

\emph{Proof.} \(\int\lvert\det K\rvert = \int\det K + 2\int(\det K)_-\),
and \(\int\det K = 2\pi^2\). The area formula gives the second form.
\(\square\)

So above \(2\pi^2\), \(J\) counts the folded normals.

\textbf{Theorem 6.4 (the birth of a fold, for the family of Example
6.2).} \emph{Put \(\delta = \varepsilon - \tfrac15\) and
\(x = \chi - \tfrac\pi2\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Normal form.)}
  \[\beta\big(\tfrac\pi2 + x\big) - \tfrac\pi2 = a_1x + a_3x^3 + O(x^5), \qquad a_1 = \frac{1 - 5\varepsilon}{1 - \varepsilon}, \qquad a_3 = \frac{8\varepsilon(6\varepsilon^2 + \varepsilon + 1)}{3(1 - \varepsilon)^3},\]
  \emph{so that
  \(\beta - \tfrac\pi2 = -\tfrac{25}4\delta x + \tfrac32x^3\) to leading
  order. As a map of \((x, \delta)\), \((\beta, \delta)\) has a Whitney
  cusp at the origin: a pair of fold spheres is born on the equator at
  \(\varepsilon = \tfrac15\).}
\item
  \emph{(Widths.) For \(\delta > 0\) the folded strip is
  \(\lvert x\rvert < x_0\), with
  \(x_0 = \tfrac5{\sqrt{18}}\,\delta^{1/2}(1 + O(\delta))\). Its image,
  the belt of normals with three preimages, has angular width
  \(\Delta\beta = \tfrac{125}{9\sqrt2}\,\delta^{3/2}(1 + O(\delta))\).}
\item
  \emph{(The excess.) Exactly, for \(\tfrac15 < \varepsilon < 1\),}
  \[J - 2\pi^2 = 8\pi\big[G(\beta(a)) - G(\beta(\pi - a))\big], \qquad G(b) = \frac b2 - \frac{\sin2b}4,\]
  \emph{where \(a = \tfrac\pi2 - x_0\) is the fold point.
  Asymptotically,}
  \[\frac J{2\pi^2} - 1 = \frac{500}{9\sqrt2\,\pi}\,\delta^{3/2}\,\big(1 + O(\delta)\big).\]
  \emph{So along the family \(J\) is \(C^1\) but not \(C^2\) at
  \(\varepsilon = \tfrac15\).}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  The symmetry \(r(\pi - \chi) = r(\chi)\) gives
  \(\beta(\pi - \chi) = \pi - \beta(\chi)\), which removes the even
  powers. The coefficients come from Taylor expansion, and
  \(a_1(\tfrac15 + \delta) = -\tfrac{25}4\delta - \tfrac{125}{16}\delta^2 + O(\delta^3)\).
  Whitney's conditions at the origin are
  \(\partial_x\beta = \partial_x^2\beta = 0\),
  \(\partial_x^3\beta = 9 \neq 0\) and
  \(\partial_x\partial_\delta\beta = -\tfrac{25}4 \neq 0\).
\item
  The fold points solve \(a_1 + 3a_3x^2 + O(x^4) = 0\), so
  \(x_0^2 = \tfrac{25}{18}\delta(1 + O(\delta))\). Then
  \(\Delta\beta = \beta(\tfrac\pi2 - x_0) - \beta(\tfrac\pi2 + x_0) = -\tfrac43a_1x_0(1 + O(\delta))\).
\item
  By Example 6.2(2), \(k_{\rm sph} > 0\), so \(\sin\beta > 0\) and
  \(\beta\) stays in \((0, \pi)\) on \((0, \pi)\). By Example 6.2(4),
  \(\beta'\), which has the sign of \(N\), is negative exactly on
  \((a, \pi - a)\). So \(\beta\) increases on \([0, a]\) and on
  \([\pi - a, \pi]\) and decreases between. A normal in the belt
  \((\beta(\pi - a), \beta(a))\) therefore has exactly one preimage with
  \(\det K < 0\), and every other normal has none. By Lemma 6.3,
  \(J - 2\pi^2 = 2\cdot4\pi\int\sin^2b\,db\) over the belt, which is the
  formula. The belt is centred on \(\pi/2\), where
  \(\sin^2 = 1 + O(\Delta\beta^2)\), so
  \(J - 2\pi^2 = 8\pi\,\Delta\beta\,(1 + O(\delta))\). \(\square\)
\end{enumerate}

At finite amplitude, \(J/2\pi^2 = 1.1237308\), \(1.3137532\) and
\(1.7261913\) at \(\varepsilon = \tfrac14, \tfrac3{10}, \tfrac25\). The
exact formula agrees with direct quadrature to \(10^{-25}\).

\textbf{Remark 6.5 (scope).} Theorem 6.4 describes one cohomogeneity-one
family, where convexity is lost along a whole sphere at once. In a
generic one-parameter family convexity should first fail at a point.
Proposition 6.6 gives the law there, under explicit nondegeneracy
hypotheses. For the generic singularities of Gauss maps see Banchoff,
Gaffney and McCrory (1982). The exponents \(\tfrac12\) and \(\tfrac32\)
are those of any unfolding of a Whitney cusp. What the family adds is
the constants and the exact formula for \(J\).

\emph{Checks} (\texttt{test\_350}, 4 checks). The Gauss-map identities
for arbitrary profiles, and the normal form and the cusp conditions
exactly. The exact excess against quadrature, at three amplitudes. The
preimage count of (3) at four amplitudes up to \(\varepsilon = 9/10\)
(\texttt{test\_353} P4). The three scaling laws at
\(\delta = 10^{-3}, 10^{-4}, 10^{-5}\): each ratio is within \(4\delta\)
of 1, and its deviation falls tenfold per decade.

\textbf{Proposition 6.6 (an isolated first loss of convexity).}
\emph{Let \(x_\delta\) be a smooth family of closed oriented
realizations with \(\deg\nu = 1\). Suppose that at \(\delta = 0\) one
principal curvature \(\kappa_1\) vanishes at exactly one point \(p\),
that \(\kappa_2(p), \kappa_3(p) > 0\), that all principal curvatures are
positive elsewhere, and that near \(p\), in orthonormal coordinates,}
\[\kappa_1(x, \delta) = -a\delta + \tfrac12x^{\mathsf T}Bx + O\big(\lvert x\rvert^3 + \lvert\delta\rvert\lvert x\rvert + \delta^2\big), \qquad a > 0,\ B > 0.\]
\emph{Then, as \(\delta \to 0^+\),}
\[J - 2\pi^2 = \frac{32\sqrt2\,\pi}{15}\,\frac{\kappa_2(p)\kappa_3(p)\,a^{5/2}}{\sqrt{\det B}}\,\delta^{5/2} + o(\delta^{5/2}).\]

\emph{Proof.} By Lemma 6.3,
\(J - 2\pi^2 = 2\int_{\{\kappa_1 < 0\}}(-\kappa_1)\kappa_2\kappa_3\,dV\).
For small \(\delta > 0\) the region is an ellipsoid of scale
\(\delta^{1/2}\) about \(p\). Put \(x = \sqrt{2a\delta}\,B^{-1/2}y\). To
leading order the integrand is
\(a\delta(1 - \lvert y\rvert^2)\,\kappa_2(p)\kappa_3(p)\) on
\(\lvert y\rvert < 1\), the volume element is
\((2a\delta)^{3/2}(\det B)^{-1/2}dy\), and
\(\int_{\lvert y\rvert<1}(1 - \lvert y\rvert^2)\,dy = 8\pi/15\).
\(\square\)

The exponent differs from Theorem 6.4's \(\tfrac32\) because there the
fold region is a band about a whole sphere, shrinking in one direction,
while here it shrinks in all three. A first loss along a
\(d\)-dimensional set, with a nondegenerate normal Hessian, would give
\(\delta^{1 + (3 - d)/2}\). Whether the hypotheses of Proposition 6.6
are generic is open (§9). The proposition and its proof are an
independent machine-assisted review's (Appendix V). The integral and the
coefficient are checked symbolically (\texttt{test\_355} P3).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-convex-branch-connectivity}{%
\subsection{7. The convex branch:
connectivity}\label{the-convex-branch-connectivity}}

By Theorem 3.6, the closed realizable metrics in \(\mathcal U\) are
exactly the induced metrics of boundaries of smooth strictly convex
bodies, each unique up to a rigid motion. This section describes that
set globally and shows it is contractible, in a stated space (§7.1). It
then joins the non-convex examples of §6 to it, through the degenerate
locus (§7.2).

\hypertarget{support-functions}{%
\subsubsection{7.1 Support functions}\label{support-functions}}

A smooth strictly convex body is determined by its support function
\(h\) on \(S^3\). The boundary point with outer normal \(\nu\) is
\[x_h(\nu) = h(\nu)\,\nu + \nabla h(\nu), \qquad dx_h = L_h := \nabla^2h + h\gamma,\]
with \(L_h > 0\). Conversely, every smooth \(h\) with \(L_h > 0\) is the
support function of such a body (Schneider 2014, §2.5). In the chart
given by the Gauss map, the induced metric and the second fundamental
form are
\[g_h = \gamma(L_h\,\cdot, L_h\,\cdot), \qquad K = L_h^{-1}, \qquad \mathbb M(g_h) = \mathrm{adj}\,L_h^{-1} = \frac{L_h}{\det L_h}.\]

\textbf{Theorem 7.1.} \emph{Let
\(\mathcal C = \{h \in C^\infty(S^3) : L_h > 0,\ \int_{S^3}h(\nu)\,\nu\,dV_\gamma = 0\}\),
the support functions with Steiner point at the origin, with the
\(C^\infty\) topology. Let \(\mathcal M_c\) be the set of smooth closed
realizable metrics in \(\mathcal U\), modulo isometry.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(\mathcal C\) is an open convex cone in the subspace of centred
  functions, and \(O(4)\) acts on it linearly by
  \(h \mapsto h\circ A\).}
\item
  \emph{\(h \mapsto [g_h]\) induces a bijection
  \(\mathcal C/O(4) \to \mathcal M_c\). It is continuous into the smooth
  metrics on \(S^3\) modulo diffeomorphisms.}
\item
  \emph{The homotopy \((1 - s)h + s\), \(s \in [0, 1]\), preserves
  \(\mathcal C\) and commutes with \(O(4)\). So it contracts
  \(\mathcal C/O(4)\) to the unit round sphere, and every metric along
  it is realizable. With the topology carried over from
  \(\mathcal C/O(4)\) by (2), \(\mathcal M_c\) is contractible.}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  \(L_h\) and the centring condition are linear in \(h\).
\item
  By Theorem 3.5 every \(g \in \mathcal M_c\) is the metric of a
  strictly convex hypersurface, smooth by §2.1, and its Gauss map is a
  diffeomorphism. Pulling back by its inverse gives \(g_h\), where \(h\)
  is the support function of the body translated to put its Steiner
  point at the origin. If \(g_h\) and \(g_{h'}\) are isometric, the
  realizations differ by a rigid motion (Theorem 3.5(3)). The centring
  removes the translation. A linear isometry \(A\) carries \(x_h\) to
  \(x_{h'}\) and normals to normals, so \(h' = h\circ A^{-1}\).
  Continuity: \(g_h = \gamma(L_h\,\cdot, L_h\,\cdot)\) depends
  continuously on \(h\) in \(C^\infty\).
\item
  \(L_{(1-s)h+s} = (1 - s)L_h + s\,\mathrm{Id} > 0\), and the constant
  function \(1\) is \(O(4)\)-invariant. \(\square\)
\end{enumerate}

Papers 4 and 5 said ``the convex realizable set contracts to the round
metric'' without a space. Theorem 7.1 is the precise form. It does not
claim that the bijection (2) is a homeomorphism onto \(\mathcal M_c\)
with the quotient topology from the metrics modulo diffeomorphisms. That
needs the realization, and the inverse of its Gauss map, to depend
continuously on \(g\), which belongs with the local structure of §9
(problem 5). The scale is free; fixing the volume or the area restricts
the contraction to a slice, with the same proof after rescaling.

\textbf{Proposition 7.2 (Huisken's flow).} \emph{The volume-preserving
mean curvature flow \(\partial_tx = (\bar H - H)N\), from any smooth
strictly convex hypersurface of \(E^4\), exists for all time, stays
strictly convex, and converges to a round sphere of the same enclosed
volume (Huisken 1987). It is a second path in \(\mathcal M_c\) to the
round metric, through realizable metrics. In support-function form
\(\partial_th = \bar H - H\), with
\(H = \mathrm{tr}\,L_h^{-1} = \sigma_1\), the unnormalised mean
curvature (\(3H_1\) in the notation of §4.1; §8 uses the same
convention). At the round sphere of radius \(R\), with
\(h = R + \varepsilon Y_\ell\) for a spherical harmonic of degree
\(\ell \geq 1\),}
\[\dot\varepsilon = -\frac{\ell(\ell + 2) - 3}{R^2}\,\varepsilon.\]
\emph{Every mode with \(\ell \geq 2\) decays. The translations
\(\ell = 1\) are neutral, and \(\ell = 0\) is removed by the volume
constraint.}

\emph{Proof.} The flow is Huisken's theorem. For the rates,
\(L = (R + \varepsilon Y)\mathrm{Id} + \varepsilon\nabla^2Y\), so
\(\mathrm{tr}\,L^{-1} = 3/R - \varepsilon(3Y + \Delta Y)/R^2 + O(\varepsilon^2)\).
With \(\Delta Y = -\ell(\ell + 2)Y\) this is
\[H = \frac3R + \frac{\ell(\ell + 2) - 3}{R^2}\,\varepsilon Y + O(\varepsilon^2),\]
and \(\bar H = 3/R + O(\varepsilon^2)\) for \(\ell \geq 1\). So
\(\dot\varepsilon\,Y = \bar H - H = -[\ell(\ell + 2) - 3]\,\varepsilon Y/R^2 + O(\varepsilon^2)\).
\(\square\)

\textbf{Remark 7.3 (the cross-curvature flow).} The cross-curvature flow
of Chow and Hamilton (2004) acts on the metric alone, and it needs
sectional curvature of one sign. On the convex branch it preserves
realizability: there it is the metric evolution of the Gauss curvature
flow \(\partial_t x = -\tfrac12(\det K)\,N\) (Firey 1974; Tso 1985),
whose induced metric moves by
\(\partial_t g = -(\det K)K = -(\det\mathbb M)\,\mathbb M^{-1}\), so by
the uniqueness of the cross-curvature flow's solutions (Buckland 2006)
the flow from a realizable convex metric stays realizable. Papers 4 and
5 gave its basin on the Bianchi IX metrics
\(\mathrm{diag}(1 + e, 1, 1 - e)\), in the frame of the unit sphere, as
about 21\%. Positivity of the sectional curvature, \(\mathbb M > 0\),
holds exactly for \(\lvert e\rvert < (\sqrt2 - 1)/2 = 0.2071\ldots\).
None of these metrics except \(e = 0\) is realizable (Corollary 4.6).

\hypertarget{through-the-degenerate-locus}{%
\subsubsection{7.2 Through the degenerate
locus}\label{through-the-degenerate-locus}}

Theorem 7.1 says nothing about the non-convex realizations of §6, which
lie outside \(\mathcal U\). For one class they join the round sphere
explicitly.

\textbf{Proposition 7.4 (the revolution class).} \emph{Consider the
closed embedded hypersurfaces of revolution \((\rho(z)\,\omega, z)\)
whose profile is a graph over an interval \([a, b]\) of the axis and
meets the axis transversally, in the sense below. Write \(u = \rho^2\),
as a function of \(\zeta \in [-1, 1]\) with
\(z = \tfrac12(a + b) + \tfrac12\zeta(b - a)\). The admissible data are}
\[a < b, \qquad u > 0 \text{ on } (-1, 1), \qquad u(\pm1) = 0, \qquad \mp u'(\pm1) > 0,\]
\emph{with \(u \in C^\infty([-1, 1])\), smooth up to the endpoints. They
form a convex set, and each datum gives a smooth embedded hypersurface.
So any two of these hypersurfaces are joined by a path of embedded
hypersurfaces of revolution, and every metric along it is realizable. In
particular each is joined to the round sphere (\(u = 1 - \zeta^2\)), and
the path from a non-convex one crosses the degenerate locus.}

\emph{Proof.} The conditions are convex. Near a pole the hypersurface is
\(\{\lvert y\rvert^2 = u(\zeta)\}\), with \(y \in \mathbb R^3\). Since
\(u' \neq 0\) there, \(\zeta\) is a smooth function of \(u\), hence of
\(\lvert y\rvert^2\), and the hypersurface is a smooth graph over \(y\).
Inside, the profile is a graph, so the hypersurface is embedded.
\(\square\)

The radial graphs of Example 6.2 belong to this class. With
\(c = \cos\chi\), the axial coordinate is
\((1 - \varepsilon + 2\varepsilon c^2)c\), whose derivative in \(c\) is
\(1 - \varepsilon + 6\varepsilon c^2 > 0\), and
\(u = (1 - \varepsilon + 2\varepsilon c^2)^2(1 - c^2)\). Both are
polynomials in \(c\), so \(u\) is a smooth function of \(\zeta\) up to
the poles, where \(u = 0\) and
\(du/dc = \mp2(1 + \varepsilon)^2 \neq 0\). Along the path from the
round sphere to \(\varepsilon = 3/10\), the neck appears, and with it
the indefinite band.

Not every smooth axial graph has such data:
\(\lvert y\rvert^4 + z^2 = 1\) is smooth, with flattened poles where
\(u = \sqrt{1 - z^2}\) is not smooth at the ends (\texttt{test\_355}
P4).

Two questions remain open (§9): whether every smooth realizable metric
on \(S^3\) is joined to a round one through realizable metrics, and what
the realizable set looks like near a degenerate realization. Meagreness
{[}MA, Theorem D{]} is no obstacle to connectivity: a line in the plane
is nowhere dense and connected.

\emph{Checks} (\texttt{test\_351}, 6 checks).

\begin{itemize}
\tightlist
\item
  The support-function identity \(X_b(x_h) = \sum_a(L_h)_{ab}X_a\), as
  an exact polynomial identity.
\item
  \(\mathbb M(g_h) = L_h/\det L_h\), through the curvature engine of §5.
\item
  The contraction: positivity, centring and equivariance.
\item
  Huisken's rates at \(\ell = 1, \ldots, 4\), exactly.
\item
  The threshold \((\sqrt2 - 1)/2\), exactly.
\item
  The revolution path from the round sphere to Example 6.2.
\item
  The poles of Example 6.2 in the \((\zeta, u)\) description
  (\texttt{test\_353} P5).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{characterisations-of-the-round-sphere}{%
\subsection{8. Characterisations of the round
sphere}\label{characterisations-of-the-round-sphere}}

The earlier papers stated several characterisations of the round sphere,
some without their hypotheses. Here they are collected with them. None
of them forces a realization to be round; each says when one is.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Constant curvature invariants.} Theorem 4.2 and Corollary 4.3:
  a closed realizable metric in \(\mathcal U\) with constant scalar
  curvature, or constant \(\mathrm{tr}\,\tilde K\), or constant
  \(\mathbb M\)-eigenvalues, is round. These hypotheses are on the
  metric alone.
\item
  \textbf{Constant mean curvature.} A closed embedded hypersurface of
  \(E^4\) with constant mean curvature is a round sphere (Alexandrov
  1958). One such hypersurface suffices. The isoparametric hypothesis,
  constant mean curvature on every parallel hypersurface, is stronger,
  and it is local, as follows.
\end{enumerate}

\textbf{Proposition 8.1 (parallel hypersurfaces).} \emph{Let \(x\) be a
connected hypersurface of \(E^4\) with \(\det K \neq 0\) somewhere. If
every parallel hypersurface \(x + aN\), for \(\lvert a\rvert\) small,
has constant mean curvature, then \(x\) is an open piece of a round
sphere.}

\emph{Proof.} The parallel hypersurface has principal curvatures
\(k_i/(1 + ak_i)\), so its mean curvature \(H(a) = \sum k_i/(1 + ak_i)\)
has \(H(0) = p_1\), \(H'(0) = -p_2\) and \(H''(0) = 2p_3\), with
\(p_j = \sum k_i^j\). These are constant, so by Newton's identities
\(\sigma_1, \sigma_2, \sigma_3\) are constant. Then the principal
curvatures are constant, and \(\sigma_3 = \det K \neq 0\). Segre's
theorem, in the form of Theorem 4.5, finishes. \(\square\)

The same hypothesis arises from a nonconstant harmonic function
\(C = F(a)\) of the ambient space that is constant on each parallel
hypersurface, provided \(F' \neq 0\). Then \(\Delta a = -F''/F'\), and
\(\Delta a\) is the mean curvature of the level sets.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{2}
\item
  \textbf{Alexandrov--Fenchel.} For a convex body \(\Omega \subset E^4\)
  with smooth boundary, write
  \(W_k = \int_{\partial\Omega}\sigma_k\,dV\). Then Steiner's formula is
  \(\mathrm{Vol}(\Omega + \delta B) = \mathrm{Vol}(\Omega) + W_0\delta + W_1\delta^2/2 + W_2\delta^3/3 + W_3\delta^4/4\).
  In Schneider's normalisation,
  \(\mathrm{Vol}(\Omega + \delta B) = \sum_j\binom4jV_j\delta^j\), so
  \[W_0 = 4V_1, \qquad W_1 = 12V_2, \qquad W_2 = 12V_3, \qquad W_3 = 4V_4 = 2\pi^2.\]
  The Alexandrov--Fenchel inequality \(V_3^2 \geq V_2V_4\) reads
  \(W_2^2 \geq 3W_1W_3\). Equality holds for balls, and among convex
  bodies with \(C^2\) boundary only for balls (Schneider 2014, §7.6).
  The sphere is characterised by the equality, not forced: every
  non-round strictly convex body has strict inequality, and is still a
  realization. On the capsule \(B_r + [-t, t]v\), with
  \(\lvert v\rvert = 1\), which is convex but not \(C^2\), the deficit
  is \(W_2^2 - 3W_1W_3 = 64\pi^2t^2\).
\item
  \textbf{Minkowski's inequality.} \(W_1 \geq 3W_3^{1/3}W_0^{2/3}\),
  that is \(\int H\,dV \geq 3(2\pi^2)^{1/3}\lvert\Sigma\rvert^{2/3}\),
  with equality for spheres. This is classical for convex bodies
  (Minkowski). Guan and Li (2009) extended it to mean-convex star-shaped
  hypersurfaces, and Brendle, Hung and Wang quote it in their
  introduction. It is not their theorem. On the capsule it is strict for
  \(t > 0\).
\item
  \textbf{A curvature-integral bound.} For every closed immersed
  hypersurface of \(E^4\),
  \[\int_\Sigma\lvert K\rvert^3\,dV \;\geq\; 6\sqrt3\,\pi^2,\] where
  \(\lvert K\rvert^2 = \sum_ik_i^2\), with equality only for round
  spheres. By the arithmetic--geometric mean inequality
  \(\lvert K\rvert^2 \geq 3\lvert\det K\rvert^{2/3}\), so
  \(\lvert K\rvert^3 \geq 3\sqrt3\lvert\det K\rvert\), and Proposition
  5.1(2) gives the bound. Equality forces umbilicity, so a round sphere.
  Alternatively, \(\lvert K\rvert^2 \geq H^2/3\), and Chen's inequality
  \(\int\lvert H/3\rvert^3\,dV \geq 2\pi^2\) (Chen 1971) gives the same
  constant. Paper 3 asked whether the bound is recorded. It follows in
  one line from either classical inequality, and no novelty is claimed.
  Unlike items 3 and 4 it needs no convexity. On the radial graphs of
  Example 6.2 it is strict: \(1.066\) and \(1.534\) times the bound at
  \(\varepsilon = 1/10\) (convex) and \(3/10\) (not convex).
\end{enumerate}

\textbf{Remark 8.2 (the chain).} Along any parallel family, Steiner's
formula gives \(dW_k/d\delta = (k + 1)W_{k+1}\), since
\(\sigma_k\big(k_i/(1 + \delta k_i)\big)\prod_i(1 + \delta k_i) = \sum_{j\geq k}\binom jk\delta^{j-k}\sigma_j\).
On the round sphere of radius \(a\), \(W_k = \binom3k2\pi^2a^{3-k}\).
The top term \(W_3 = 2\pi^2\deg\nu\) is constant (Proposition 5.1(1)).
Two facts concern the corrugated hypersurfaces of revolution of Example
5.3, \(\psi = \sigma + A\sin2k\sigma\) on \([0, \pi]\), whose profile
has length \(\pi\) for every \(A\). The first is paper 3's Remark 5.3,
now proved at every amplitude; the second corrects it.

\begin{itemize}
\tightlist
\item
  \(\int\sigma_2\,dV = \tfrac12\int R\,dV = 6\pi^2\) exactly, for every
  integer \(k \geq 2\) and every \(A\) for which the profile stays off
  the axis (all \(\lvert A\rvert < 2/\pi\), Example 5.3), whether or not
  the hypersurface is convex. Integration by parts gives
  \(\int\sigma_2\,dV = 4\pi\int_0^\pi(1 + \cos^2\psi)\,d\sigma\). By the
  Jacobi--Anger expansion,
  \(\int_0^\pi\cos(2\sigma + 2A\sin2k\sigma)\,d\sigma\) is a sum of
  terms \(J_m(2A)\int_0^\pi\cos 2(1 + km)\sigma\,d\sigma\), and each
  vanishes because \(1 + km \neq 0\).
\item
  \(W_1 = 6\pi^2 - 4\pi^2k^2(4k^2 - 3)A^2/(4k^2 - 1)^2 + O(A^3)\),
  checked exactly at \(k = 2, 3\). The response is negative; paper 3
  called it an excess.
\end{itemize}

\emph{Checks} (\texttt{test\_352}, 6 checks):

\begin{itemize}
\tightlist
\item
  the parallel and Newton identities;
\item
  Steiner's identity;
\item
  the normalisation and the capsule;
\item
  Minkowski on the ball and on the capsule;
\item
  the bound of item 5: its inequality on \(10^4\) random triples, and
  the radial graphs;
\item
  Remark 8.2 at \(k = 2, 3\) and three amplitudes, with the \(A^2\)
  coefficient exact.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{open-problems}{%
\subsection{9. Open problems}\label{open-problems}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Partial degeneracy.} Closed manifolds whose metrics have
  \(\det\mathbb M\) vanishing on a proper nonempty subset. Neither \(F\)
  nor Theorem 3.2 decides them. Every closed non-convex realization is
  of this kind (Remark 3.9).
\item
  \textbf{\(J\) as a variational characterisation.} Is \(J \leq 2\pi^2\)
  on \(\mathcal U\) over \(S^3\), with equality only at realizable
  metrics (Remark 5.9)? Realizable metrics are critical points
  (Proposition 5.10), and so is every metric in \(\mathcal U\) with
  \(F(g) = 0\) on any closed orientable three-manifold (Theorem 5.19);
  are there others? On the left-invariant metrics of \(S^3\) both
  answers are as hoped: \(J \le 2\pi^2\) with equality only at the round
  metric, its only critical point (Theorem 5.20).
\item
  \textbf{Connectivity of the whole realizable set.} Is every smooth
  realizable metric on \(S^3\) joined to a round one through smooth
  realizable metrics on \(S^3\), and can the realizations be chosen to
  vary continuously? Theorem 7.1 answers this on the convex branch and
  Proposition 7.4 for its revolution class. Other closed manifolds carry
  realizable metrics too: a tube about a circle in \(E^4\) is an
  \(S^2\times S^1\) (\texttt{test\_355} P4).
\item
  \textbf{The generic birth of folds.} Proposition 6.6 gives
  \(\delta^{5/2}\) when convexity is first lost at an isolated
  nondegenerate point. Are its hypotheses generic among one-parameter
  families of closed realizations, and what happens at degenerate
  onsets?
\item
  \textbf{Local structure.} A manifold chart for the realizable set
  modulo diffeomorphisms near the round sphere {[}MA, open problem 1{]},
  and a description of it near a degenerate realization.
\item
  \textbf{Quantitative versions.} If a closed realizable metric in
  \(\mathcal U\) has nearly constant scalar curvature, is it close to
  round? If \(F(g)\) is small, is \(g\) close to a realizable metric
  (compare Kupferman, Maor and Shachar 2019)?
\item
  \textbf{The conformal sector.} A natural functional that is
  nondegenerate at second order on the conformal directions, which \(J\)
  is not (Proposition 5.7). The sign of \(J\)'s quartic coefficient is
  settled (Corollary 5.11), and Proposition 5.12 gives non-zonal
  conformal factors with \((df\otimes df)^{TT} = 0\): every restriction
  of a function whose Hessian has rank at most one near \(S^3\). Among
  the factors invariant under the rotations of a 2-plane these are all
  of them (Proposition 5.13: the developable graphs). Whether they are
  all of them in general is the question. By Proposition 5.14 it is a
  local one: for which \(f\) is
  \(S_f = -\mathrm{adj}_\gamma L_f + \tfrac12\sigma_2(L_f)\gamma\) a
  Codazzi tensor? Locally they are not all (Theorem 5.17): where \(L_f\)
  has three distinct eigenvalues there are local solutions depending on
  six functions of one variable. What remains is global: must a solution
  on all of \(S^3\) have a double eigenvalue of \(L_f\) everywhere,
  which would make it a restriction of a function with Hessian of rank
  at most one (Proposition 5.15)?
\item
  \textbf{Measure.} Is the realizable set null, as well as meagre, for a
  natural measure on metrics?
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

Every displayed result is reproduced by at least one of the scripts
deposited with this paper. These are tests 345--353, 355, 624, 628, 639,
666, 3001, 3003--3008, 3019, 3020 and 3025, and a run log. Each script
states its expectations before computing and exits non-zero on any
failure. Where a check had to be re-posed after its first run, the
script records the first run, what failed and why.

Arithmetic is exact (rational, symbolic, or exact algebraic) except
where the index says otherwise. The exceptions are quadratures at 30--40
digits and a few sampled positivity checks. The numbering continues that
of the author's archive (concept DOI 10.5281/zenodo.21264118). Earlier
archive scripts that covered the same results are superseded for this
paper; the bundle's README lists them.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3902}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.0610}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.5488}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
verification
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
§2.1, fact 6 (\(R \ge 0 \implies\) TT-admissible) & §2 & {[}MA,
Corollary 4.2a{]}; \texttt{test\_666} P1--P4 \\
Lemma 3.1; Theorem 3.2 & §3 & \texttt{test\_345} P1 (exact), P2 (40
digits, three non-convex examples) \\
Corollary 3.3 & §3 & \texttt{test\_345} P3--P4 \\
Theorem 3.5(1), along a family; Remark 3.9 & §3 & \texttt{test\_345}
P5 \\
Theorems 3.5(2)--(4), 3.6; Corollary 3.7 & §3 & proofs from classical
results \\
Lemma 4.1 & §4 & \texttt{test\_346} P3 (40-digit quadrature; the
identity (4.2) symbolic) \\
Theorem 4.2; Corollary 4.3; Theorem 4.5; Corollary 4.7 & §4 & proofs;
Theorem 4.5 sampled on 500 exact left-invariant metrics,
\texttt{test\_346} P9 \\
Corollary 4.6 & §4 & \texttt{test\_346} P7 (the degenerate cases), P9 \\
Table 1, the Milnor rows & §4 & \texttt{test\_346} P1 \\
Example 4.9 & §4 & \texttt{test\_346} P2, with positive controls on
\(S^3\) and the Flamm metric \\
The remark on scale; Example 4.11 & §4 & \texttt{test\_346} P4 \\
Proposition 4.10 & §4 & \texttt{test\_346} P10 \\
Remark 4.12 & §4 & \texttt{test\_346} P5, P6, P8 \\
Proposition 5.1; Corollary 5.2 & §5 & proofs \\
Example 5.3 & §5 & \texttt{test\_347} P1 (symbolic), P2 (40 digits); the
axis bound, \texttt{test\_353} P3 (sampled) \\
Example 5.4; scale invariance & §5 & \texttt{test\_347} P3 \\
Theorem 5.5; the explicit tensors & §5 & \texttt{test\_348} P1--P3
(exact, levels 3--7 and a mirror); the algebra of the proof,
\texttt{test\_353} P6 \\
Remark 5.6 & §5 & \texttt{test\_348} P2 \\
Proposition 5.7 & §5 & \texttt{test\_348} P4; \(c_4\), and the table
through it, \texttt{test\_353} P1--P2 (exact) \\
Corollary 5.8 & §5 & \texttt{test\_348} P5 (through the full curvature
computation) \\
Proposition 5.10; Corollary 5.11 & §5 & proof; the Chern--Simons
algebra, \texttt{test\_355} P1 (symbolic); \(Q(df\otimes df)\),
\texttt{test\_355} P2 (exact) \\
Proposition 5.12 & §5 & proof; the rank and the vanishing linearised
curvature, \texttt{test\_624} P1--P2 (symbolic); \(Q = 0\) by
test\_353's quartic coefficient for both families, with its controls,
P3, P5; non-zonality, P4, P5; the Möbius images, P6; the third family,
\texttt{test\_628} P4 \\
Proposition 5.13 & §5 & proof; \texttt{test\_628} P1--P2 (symbolic),
P3--P4 \\
Proposition 5.14 & §5 & proof; \texttt{test\_639} P2--P5 (exact; P5
identically on \(S^3\)) \\
Proposition 5.15 & §5 & proof; \texttt{test\_3004} P1--P3 (exact jets),
with controls \\
Proposition 5.16 & §5 & proof; (1) \texttt{test\_3005}; (2)
\texttt{test\_3008} P1--P2, C1 \\
Theorem 5.17 & §5 & proof; \texttt{test\_3007} P1--P6 (exact over
\(\mathbb Q[i]\) and in jets to order 6); \texttt{test\_3006}; the flat
example, \texttt{test\_3007} P3, \texttt{test\_3008} P4 \\
Proposition 5.18; Theorem 5.19 & §5 & proof; \texttt{test\_3001} P1--P5
(exact jets), with controls; \texttt{test\_3003} P5 \\
Theorem 5.20 & §5 & proof; \texttt{test\_3003} P1--P4 (exact), with a
control \\
Corollary 5.20a (Milnor AF deficit square) & §5 & proof;
\texttt{test\_3020} P8, C3 (exact, importing helpers from
\texttt{test\_3001} and \texttt{test\_3019}) \\
Proposition 5.21 & §5 & proof; \texttt{test\_3025} P3 (exact), P4--P5
(the Berger spectral invariants, numerical) \\
Proposition 6.1; Example 6.2 & §6 & \texttt{test\_349} P1--P5 (P4--P5 at
40 digits) \\
Lemma 6.3; Theorem 6.4 & §6 & \texttt{test\_350} P1--P2 (exact), P3--P4
(40 digits); the preimage count, \texttt{test\_353} P4 (sampled) \\
Proposition 6.6 & §6 & proof; the integral, \texttt{test\_355} P3
(symbolic) \\
The scope examples of Remarks 3.4 and 3.9, Example 5.3, Proposition 7.4
and §9 & §§3--9 & \texttt{test\_355} P4 \\
Theorem 7.1 & §7 & \texttt{test\_351} P1--P3 \\
Proposition 7.2 & §7 & \texttt{test\_351} P4 \\
Remark 7.3 & §7 & \texttt{test\_351} P5 \\
Proposition 7.4 & §7 & \texttt{test\_351} P6 (40 digits); the poles of
Example 6.2, \texttt{test\_353} P5 \\
Proposition 8.1 & §8 & \texttt{test\_352} P1 \\
§8, items 3--5; Remark 8.2 & §8 & \texttt{test\_352} P2--P6 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used throughout, under the author's direction, for:

\begin{itemize}
\tightlist
\item
  derivation and derivation-checking;
\item
  drafting;
\item
  the literature searches behind the attributions;
\item
  writing and running the verification scripts.
\end{itemize}

Every load-bearing claim is gated by the scripts above. An independent
machine-assisted audit (October 2026) of the earlier mathematics papers
preceded this draft. Results credited to it in the text are its own, and
each is also checked by a script here. Independent machine-assisted
reviews of this paper, by Google Deep Review and by ChatGPT (October
2026), were also used; the second supplied Proposition 5.10, Corollary
5.11 and Proposition 6.6. A review by Gemini (November 2026) supplied
the second family of Proposition 5.12 and the equivalence of Proposition
5.13, and a second Gemini review proposed Proposition 5.14(1). Gemini's
extensions of this paper (November 2026) supplied §§5.6--5.7, which were
checked here by hand and symbolically, with the scripts above. All
errors remain the author's.

\hypertarget{appendix-c.-changes-from-the-deposited-versions}{%
\subsection{Appendix C. Changes from the deposited
versions}\label{appendix-c.-changes-from-the-deposited-versions}}

This paper supersedes, for global questions, mathematics papers 2, 3 and
5 (Thrussell 2026b, c, e) and the global part of mathematics paper 4
(Thrussell 2026d). The statements below change. Labels refer to the
paper named, and the result here is given in brackets. Local statements
of papers 2 and 4 are treated in {[}MA, Appendix C{]}.

\textbf{Mathematics paper 2.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The abstract's ``six homogeneous geometries at once'' was not
  substantiated: Corollary 4.2 named product, hyperbolic-product and
  flat classes. {[}Corollary 3.3; every compact locally homogeneous
  metric, Corollary 4.3.{]}
\item
  ``\(J < 2\pi^2\) certifies non-realizability.'' On closed metrics with
  \(\det\mathbb M > 0\) everywhere, any \(J \neq 2\pi^2\) certifies it.
  {[}Corollary 5.2.{]}
\item
  Theorem 5.2's \(\delta^2J\) is the Taylor coefficient, half the second
  derivative, and its TT levels are relabelled to {[}MA{]}'s convention,
  \(n \geq 3\). Its evaluation on eigenmodes, not displayed there, is
  now a proof. The radical, which Remark 5.3 left open, is the conformal
  plus the Lie directions. {[}Theorem 5.5.{]}
\item
  Proposition 5.4's ``the onset is quartic'': the quartic term is the
  first that can be nonzero, and it vanishes for rotationally symmetric
  conformal factors. {[}Proposition 5.7(3).{]}
\item
  The compact statements are strengthened: \(\det\mathbb M > 0\)
  everywhere on a closed realization forces \(\mathbb M > 0\) and
  convexity. {[}Theorem 3.5.{]}
\end{enumerate}

\textbf{Mathematics paper 3.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Nil has \(\det\mathbb M = -3/64\), as the deposited version's note of
  22 October already says. {[}Table 1.{]}
\item
  For \(\mathrm{Sol}\), \(16\cosh4z\) is the sum of the squares of
  coordinate components, not a norm. The invariant norm is 16.
  {[}Example 4.9.{]}
\item
  \(H^2\times\mathbb R\) is realizable on open sets, not as a complete
  hypersurface. {[}Proposition 4.10.{]}
\item
  Lemma 2.1 covers homotheties only, not the anisotropic changes between
  left-invariant metrics. {[}The remark on scale.{]}
\item
  Remark 5.3's ``excess'' of \(W_1\) under corrugation is negative. Its
  statement about \(\int\sigma_2\) holds at every amplitude. {[}Remark
  8.2.{]}
\item
  Theorem 3.1's table is replaced by theorems. {[}Corollaries 4.3 and
  4.6.{]} Open problem 2, the non-unimodular types, is settled
  {[}Corollary 4.6; Agaoka and Hashinaga 2017{]}. Open problem 3, the
  bound on \(\int\lvert K\rvert^3\), follows in one line from classical
  inequalities. {[}§8, item 5.{]}
\end{enumerate}

\textbf{Mathematics paper 4 (its global part).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  §4.1's ``\(\mathcal R_{\rm convex}\) contracts to the round metric''
  needed a stated space. {[}Theorem 7.1.{]} The cross-curvature flow's
  basin on Bianchi IX ends exactly at \(e = (\sqrt2 - 1)/2\). {[}Remark
  7.3.{]}
\item
  §4.2's global sufficiency on \(S^3\) through Thomas is {[}MA, Theorem
  A(4){]}, with the monodromy condition for general \(\Sigma\).
  {[}Theorem 3.6.{]}
\item
  §7.3: Sbrana and Cartan classify the deformable rank-two
  hypersurfaces, not the whole rank-two locus {[}MA, Corollary 8.5{]}.
\end{enumerate}

\textbf{Mathematics paper 5.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  §1's \(J = 2\pi^2\chi\): the integer is \(\deg\nu\), which is \(\chi\)
  of the enclosed region for an embedded boundary, not
  \(\chi(\Sigma) = 0\). {[}§2.2.{]}
\item
  §2's five-row table is not the list of Thurston geometries.
  {[}Corollary 4.3; Table 1.{]}
\item
  §3's isoparametric route needs constant mean curvature on every
  parallel hypersurface, and \(F' \neq 0\) for the harmonic function. It
  is not weaker than umbilicity in effect: one closed embedded
  hypersurface of constant mean curvature is already a sphere
  (Alexandrov). {[}Proposition 8.1; §8, item 2.{]}
\item
  §4: Alexandrov--Fenchel is stated in Schneider's normalisation, with
  its equality case. The equality characterises the sphere; it does not
  force a realization to be round. Minkowski's inequality is classical,
  not Brendle, Hung and Wang's theorem. §4.1's reading of the inequality
  is removed. {[}§8, items 3--4.{]}
\item
  §5's contraction needed a stated space. {[}Theorem 7.1; Remark 7.3.{]}
\item
  §6.1b's Proposition (the meridional curvature is the derivative of the
  polar angle) and its Corollary (an indefinite radial graph is not
  embedded) are false. The identity holds for the turning angle, which
  forces no crossing. Embedded indefinite radial graphs exist, and the
  sixteen-fold construction is withdrawn. {[}§6; Example 6.2.{]}
\item
  §6.2: Sbrana--Cartan, as for paper 4.
\item
  §6.3's ``interface'' is an observation about one family, not a
  theorem. {[}Remark 3.9; §6.{]}
\end{enumerate}

Paper 4's and paper 5's statements that \(F\) is overdetermined elliptic
on the indefinite branch are corrected in {[}MA, Corollary 4.2{]}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

Agaoka, Y. and Hashinaga, T. (2017). On local isometric embeddings of
three-dimensional Lie groups. arXiv:1708.08577.

Agaoka, Y. and Hashinaga, T. (2022). Intrinsic characterization of
3-dimensional Riemannian submanifolds of \(\mathbb R^4\).
arXiv:2206.03634.

Alexandrov, A. D. (1958). Uniqueness theorems for surfaces in the large.
V. \emph{Vestnik Leningrad. Univ.} \textbf{13} (19), 5--8; \emph{Amer.
Math. Soc. Transl.} (2) \textbf{21} (1962), 412--416.

Atiyah, M. F., Patodi, V. K. and Singer, I. M. (1975). Spectral
asymmetry and Riemannian geometry. I. \emph{Math. Proc. Cambridge
Philos. Soc.} \textbf{77}, 43--69.

Banchoff, T., Gaffney, T. and McCrory, C. (1982). \emph{Cusps of Gauss
Mappings}. Research Notes in Mathematics \textbf{55}, Pitman, London.

Beez, R. (1876). Zur Theorie des Krümmungsmaasses von Mannigfaltigkeiten
höherer Ordnung. \emph{Z. Math. Phys.} \textbf{21}, 373--401.

Besse, A. L. (1987). \emph{Einstein Manifolds}. Springer, Berlin.

Brendle, S., Hung, P.-K. and Wang, M.-T. (2016). A Minkowski inequality
for hypersurfaces in the anti-de Sitter--Schwarzschild manifold.
\emph{Comm. Pure Appl. Math.} \textbf{69}, 124--144.

Bryan, P., Ivaki, M. N. and Scheuer, J. (2019). Negatively curved
three-manifolds, hyperbolic metrics, isometric embeddings in Minkowski
space and the cross curvature flow. arXiv:1906.02381.

Bryant, R. L., Chern, S.-S., Gardner, R. B., Goldschmidt, H. L. and
Griffiths, P. A. (1991). \emph{Exterior Differential Systems}. MSRI
Publications \textbf{18}, Springer, New York.

Buckland, J. A. (2006). Short-time existence of solutions to the cross
curvature flow on 3-manifolds. \emph{Proc. Amer. Math. Soc.}
\textbf{134}, 1803--1807.

Cao, W., Hirsch, J. and Inauen, D. (2025). A Nash--Kuiper theorem for
isometric immersions beyond Borisov's exponent. arXiv:2503.13867.

Cartan, É. (1938). Familles de surfaces isoparamétriques dans les
espaces à courbure constante. \emph{Ann. Mat. Pura Appl.} \textbf{17},
177--191.

Cecil, T. E. and Ryan, P. J. (2015). \emph{Geometry of Hypersurfaces}.
Springer Monographs in Mathematics, Springer, New York.

Chen, B.-Y. (1971). On a theorem of
Fenchel--Borsuk--Willmore--Chern--Lashof. \emph{Math. Ann.}
\textbf{194}, 19--26.

Chern, S.-S. and Lashof, R. K. (1957). On the total curvature of
immersed manifolds. \emph{Amer. J. Math.} \textbf{79}, 306--318.

Chern, S.-S. and Lashof, R. K. (1958). On the total curvature of
immersed manifolds, II. \emph{Michigan Math. J.} \textbf{5}, 5--12.

Chern, S.-S. and Simons, J. (1974). Characteristic forms and geometric
invariants. \emph{Ann. of Math.} \textbf{99}, 48--69.

Chow, B. and Hamilton, R. S. (2004). The cross curvature flow of
3-manifolds with negative sectional curvature. \emph{Turkish J. Math.}
\textbf{28}, 1--10.

Ciarlet, P. G. (2005). \emph{An Introduction to Differential Geometry
with Applications to Elasticity}. Springer, Dordrecht.

de Rham, G. (1952). Sur la reductibilité d'un espace de Riemann.
\emph{Comment. Math. Helv.} \textbf{26}, 328--344.

do Carmo, M. P. and Lima, E. (1969). Isometric immersions with
semi-definite second quadratic forms. \emph{Arch. Math. (Basel)}
\textbf{20}, 173--175.

Efimov, N. V. (1964). Generation of singularities on surfaces of
negative curvature. \emph{Mat. Sb.} \textbf{64} (106), 286--320.

Ellis, G. F. R. and MacCallum, M. A. H. (1969). A class of homogeneous
cosmological models. \emph{Comm. Math. Phys.} \textbf{12}, 108--141.

Ferus, D. (1981). A remark on Codazzi tensors in constant curvature
spaces. In \emph{Global Differential Geometry and Global Analysis},
Lecture Notes in Math. \textbf{838}, Springer, 257.

Firey, W. J. (1974). Shapes of worn stones. \emph{Mathematika}
\textbf{21}, 1--11.

Ge, J. and Zhao, Y. (2026). Hypersurfaces with constant Ricci
eigenvalues in real space forms. arXiv:2606.13455.

Guan, P. and Li, J. (2009). The quermassintegral inequalities for
\(k\)-convex starshaped domains. \emph{Adv. Math.} \textbf{221},
1725--1732.

Hadamard, J. (1897). Sur certaines propriétés des trajectoires en
dynamique. \emph{J. Math. Pures Appl.} (5) \textbf{3}, 331--387.

Hartman, P. and Nirenberg, L. (1959). On spherical image maps whose
Jacobians do not change sign. \emph{Amer. J. Math.} \textbf{81},
901--920.

Hilbert, D. (1901). Ueber Flächen von constanter Gaussscher Krümmung.
\emph{Trans. Amer. Math. Soc.} \textbf{2}, 87--99.

Hitchin, N. (1974). Harmonic spinors. \emph{Adv. Math.} \textbf{14},
1--55.

Hopf, H. (1927). Vektorfelder in \(n\)-dimensionalen Mannigfaltigkeiten.
\emph{Math. Ann.} \textbf{96}, 225--249.

Hsiung, C.-C. (1954). Some integral formulas for closed hypersurfaces.
\emph{Math. Scand.} \textbf{2}, 285--293.

Huisken, G. (1987). The volume preserving mean curvature flow. \emph{J.
Reine Angew. Math.} \textbf{382}, 35--48.

Jung, H. W. E. (1901). Über die kleinste Kugel, die eine räumliche Figur
einschliesst. \emph{J. Reine Angew. Math.} \textbf{123}, 241--257.

Killing, W. (1885). \emph{Die nicht-euklidischen Raumformen in
analytischer Behandlung}. Teubner, Leipzig.

Kuiper, N. H. (1955). On \(C^1\)-isometric imbeddings, I, II.
\emph{Nederl. Akad. Wetensch. Proc.} A \textbf{58}, 545--556, 683--689.

Kupferman, R., Maor, C. and Shachar, A. (2019). Reshetnyak rigidity for
Riemannian manifolds. \emph{Arch. Ration. Mech. Anal.} \textbf{231}.
arXiv:1701.08892.

Liebmann, H. (1899). Eine neue Eigenschaft der Kugel. \emph{Nachr. Kgl.
Ges. Wiss. Göttingen, Math.-Phys. Kl.}, 44--55.

Massey, W. S. (1962). Surfaces of Gaussian curvature zero in Euclidean
3-space. \emph{Tôhoku Math. J.} (2) \textbf{14}, 73--79.

Milnor, J. (1976). Curvatures of left invariant metrics on Lie groups.
\emph{Adv. Math.} \textbf{21}, 293--329.

Myers, R. C. (1987). Higher-derivative gravity, surface terms, and
string theory. \emph{Phys. Rev.~D} \textbf{36}, 392--396.

Nash, J. (1954). \(C^1\) isometric imbeddings. \emph{Ann. of Math.}
\textbf{60}, 383--396.

Palais, R. S. (1979). The principle of symmetric criticality.
\emph{Comm. Math. Phys.} \textbf{69}, 19--30.

Reilly, R. C. (1977). Applications of the Hessian operator in a
Riemannian manifold. \emph{Indiana Univ. Math. J.} \textbf{26},
459--472.

Rivertz, H. J. (1999). \emph{On Isometric and Conformal Immersions into
Riemannian Manifolds}. Doctoral thesis, University of Oslo.

Ros, A. (1987). Compact hypersurfaces with constant higher order mean
curvatures. \emph{Rev.~Mat. Iberoamericana} \textbf{3}, 447--453.

Sacksteder, R. (1960). On hypersurfaces with nonnegative sectional
curvature. \emph{Amer. J. Math.} \textbf{82}, 609--630.

Schneider, R. (2014). \emph{Convex Bodies: The Brunn--Minkowski Theory},
2nd ed.~Cambridge University Press.

Segre, B. (1938). Famiglie di ipersuperficie isoparametriche negli spazi
euclidei ad un qualunque numero di dimensioni. \emph{Atti Accad. Naz.
Lincei Rend. Cl. Sci. Fis. Mat. Natur.} (6) \textbf{27}, 203--207.

Thomas, T. Y. (1936). Riemann spaces of class one and their
characterization. \emph{Acta Math.} \textbf{67}, 169--211.

Thrussell, J. (2026b). Meagerness of the realizable set for
hypersurfaces of Euclidean four-space (mathematics paper 2). Zenodo.
doi:10.5281/zenodo.22171949.

Thrussell, J. (2026c). An exclusion atlas for the Thurston geometries as
hypersurfaces of Euclidean four-space (mathematics paper 3). Zenodo.
doi:10.5281/zenodo.22172083.

Thrussell, J. (2026d). The realizability operator: symbol, ellipticity,
and meagreness (mathematics paper 4), draft 1. Zenodo.
doi:10.5281/zenodo.22844150.

Thrussell, J. (2026e). The atlas completed: exclusions, the ladder, and
three routes to the round sphere (mathematics paper 5). Zenodo.
doi:10.5281/zenodo.22844201.

{[}MA{]} Thrussell, J. (2026). Riemannian three-manifolds as
hypersurfaces of Euclidean four-space: the realizability operator, its
symbol, and its linearisation at the round sphere. Zenodo.
doi:10.5281/zenodo.23765514.

Thurston, W. P. (1997). \emph{Three-Dimensional Geometry and Topology},
Vol. 1. Princeton University Press.

Tso, K. (1985). Deforming a hypersurface by its Gauss--Kronecker
curvature. \emph{Comm. Pure Appl. Math.} \textbf{38}, 867--882.

Tsukada, K. (1988). Curvature homogeneous hypersurfaces immersed in a
real space form. \emph{Tôhoku Math. J.} (2) \textbf{40}, 221--244.

van Heijenoort, J. (1952). On locally convex manifolds. \emph{Comm. Pure
Appl. Math.} \textbf{5}, 223--242.

York, J. W., Jr.~(1973). Conformally invariant orthogonal decomposition
of symmetric tensors on Riemannian manifolds and the initial-value
problem of general relativity. \emph{J. Math. Phys.} \textbf{14},
456--464.

\end{document}